\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,microtype}
\usepackage[margin=24mm,top=22mm,bottom=21mm,headheight=14pt,headsep=12pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{fancyhdr,needspace,etoolbox}
\usepackage[unicode,hidelinks,bookmarksnumbered,bookmarksdepth=1]{hyperref}
\ifdefined\pdfgentounicode
  \input{glyphtounicode}
  \pdfglyphtounicode{parenleftbig}{0028}
  \pdfglyphtounicode{parenrightbig}{0029}
  \pdfglyphtounicode{parenleftbigg}{0028}
  \pdfglyphtounicode{parenrightbigg}{0029}
  \pdfglyphtounicode{braceleftBigg}{007B}
  \pdfglyphtounicode{vextendsingle}{007C}
  \pdfglyphtounicode{vextenddouble}{2016}
  \pdfglyphtounicode{hatwider}{0302}
  \pdfglyphtounicode{tildewide}{0303}
  \pdfglyphtounicode{radicalbig}{221A}
\fi
\hypersetup{
  pdftitle={Local boundary regularity of bounded realizations of Teichm\"uller space},
  pdfauthor={Kefeng Liu and Liangdi Zhang},
  pdfsubject={Boundary regularity and the Teichm\"uller distance},
  pdfkeywords={Teichm\"uller space, Bers embedding, Levi form, analytic discs, Kobayashi distance}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem*{openquestion}{Open question}
\numberwithin{equation}{section}
\newcommand{\Cplx}{\mathbb C}
\newcommand{\R}{\mathbb R}
\newcommand{\D}{\mathbb D}
\newcommand{\B}{\mathbb B}
\newcommand{\T}{\mathcal T}
\newcommand{\X}{\mathcal X}
\newcommand{\eps}{\varepsilon}
\newcommand{\loc}{\mathrm{loc}}
\newcommand{\ii}{\mathrm i}
\newcommand{\id}{\mathrm{id}}
\newcommand{\Aut}{\operatorname{Aut}}
\newcommand{\Lip}{\operatorname{Lip}}
\newcommand{\rank}{\operatorname{rank}}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\renewcommand{\Re}{\operatorname{Re}}
\renewcommand{\Im}{\operatorname{Im}}
\allowdisplaybreaks[1]
\makeatletter
\renewcommand{\section}{\@startsection{section}{1}{\z@}%
 {-2.8ex \@plus -.6ex \@minus -.3ex}{1.35ex \@plus .2ex}%
 {\centering\normalfont\large\scshape}}
\renewcommand{\@seccntformat}[1]{\csname the#1\endcsname.\enspace}
\renewcommand{\subsection}{\@startsection{subsection}{2}{\z@}%
 {-2.4ex \@plus -.6ex \@minus -.2ex}{.9ex \@plus .2ex}%
 {\normalfont\normalsize\bfseries}}
\renewcommand*\l@section{\@dottedtocline{1}{0pt}{1.75em}}
\renewcommand{\tableofcontents}{%
 \par\medskip\begingroup\small
 \centerline{\scshape Contents}\nobreak\smallskip\@starttoc{toc}\endgroup\par}
\AtBeginEnvironment{proof}{\@beginparpenalty\@M}
\newcommand{\keepwithproof}{%
  \@endparpenalty\@M
  \postdisplaypenalty\@M
  \interlinepenalty\@M}
\AtBeginEnvironment{lemma}{\keepwithproof}
\AtBeginEnvironment{proposition}{\keepwithproof}
\AtBeginEnvironment{corollary}{\ifnum\value{section}>1 \keepwithproof\fi}
\AtBeginEnvironment{theorem}{\ifnum\value{section}>1 \keepwithproof\fi}
\makeatother
\pretocmd{\section}{\par\Needspace*{5.8\baselineskip}}{}{}
\pretocmd{\subsection}{\par\Needspace*{6.5\baselineskip}}{}{}
\AtBeginEnvironment{theorem}{\par\Needspace*{3.8\baselineskip}}
\AtBeginEnvironment{lemma}{\par\Needspace*{3.8\baselineskip}}
\AtBeginEnvironment{proposition}{\par\Needspace*{3.8\baselineskip}}
\AtBeginEnvironment{corollary}{\par\Needspace*{3.8\baselineskip}}
\AtBeginEnvironment{openquestion}{\par\Needspace*{3.8\baselineskip}}
\AtBeginDocument{%
 \setlength{\abovedisplayskip}{8.4pt plus 2.5pt minus 3pt}%
 \setlength{\belowdisplayskip}{8.4pt plus 2.5pt minus 3pt}%
 \setlength{\abovedisplayshortskip}{2pt plus 2pt}%
 \setlength{\belowdisplayshortskip}{5pt plus 2pt minus 2pt}}
\title{Local boundary regularity of bounded\\
       realizations of Teichm\"uller space}
\author{Kefeng Liu and Liangdi Zhang}
\date{}
\begin{document}
\thispagestyle{plain}
\begin{center}
\makeatletter
{\Large\bfseries\@title\par}
\medskip
{\large\scshape\@author\par}
\makeatother
\end{center}

\begin{abstract}
No bounded realization of a Teichm\"uller space of complex dimension
$n\ge2$ has a $C^{1,1}$ boundary patch. In dimension two we exclude
$C^1$ patches and give a uniform positive lower bound for the
Lipschitz constant of a boundary graph in one real direction.
On generic transverse sections we exclude $C^1$ patches for
$n=2$ and $C^2$ patches for $n\ge3$. These results extend to
complete totally geodesic complex submanifolds of dimension at
least two.
\end{abstract}

{\small\noindent\textit{2020 Mathematics Subject Classification.}
Primary 32G15. Secondary 32F45, 32V25, 30F60.\par
\par}
\tableofcontents

\section{Introduction}\label{sec:intro}
\begingroup
\setlength{\parskip}{3pt plus 1.2pt minus .4pt}

Let $\T_{g,m}$ be the Teichm\"uller space of a surface of genus
$g$ with $m$ punctures, where $2g-2+m>0$. Set $n=3g-3+m$.
A \emph{bounded realization} of $\T_{g,m}$ is a bounded domain
$D\subset\Cplx^n$ biholomorphic to $\T_{g,m}$. Such a realization
exists by the Bers embedding theorem~\cite[correction, p.~465]{BersEmbed}.

For closed surfaces of genus $g\ge2$, Yau~\cite[p.~328]{Yau}
observed that $\partial D$ cannot be smooth.
Gupta and Seshadri~\cite[Theorem~1.2]{GS} and
Zimmer~\cite[Corollary~1.5]{Zimmer} ruled out $C^2$ boundaries,
and Pu and Wang~\cite[Theorem~1.11]{PW} excluded piecewise
$C^2$ boundaries.

These global obstructions leave open whether $\partial D$
can be smooth near a single point. A nonempty relatively open
set $M\subset\partial D$ is a \emph{$C^k$ patch} if, near each
point of $M$, $D=\{\rho<0\}$ for a real $C^k$ function $\rho$
with $d\rho\ne0$ on $\{\rho=0\}$. For a \emph{$C^{1,1}$ patch}
we require the first derivatives of $\rho$ to be locally Lipschitz.

One approach to the local problem uses convexity. For closed surfaces,
Gupta and Seshadri~\cite[Theorem~1.1 and Conjecture~2]{GS}
excluded locally strictly convex points and conjectured that
no boundary point is locally convex. Liu and Wang~\cite[p.~867]{LW}
ruled out local log-type convexity.

Liu, Pu and Wang~\cite[Corollary~1.3 and Theorem~1.4]{LPW}
excluded locally convex $C^2$ patches for $n\ge2$ and all locally
convex points for $n=2$. Kuai, Liu, Pu and Wang~\cite[Theorem~1]{KLPW}
settled the conjecture for all $n\ge2$, including punctured surfaces.

A smooth patch need not contain a locally convex point.
The following theorem removes the convexity assumption in
\cite[Theorem~1.4]{LPW} and lowers the regularity from $C^2$
to $C^{1,1}$.

\begin{theorem}\label{main}
Let $D$ be a bounded realization of $\T_{g,m}$ of complex dimension
$n\ge2$. Then $\partial D$ has no $C^{1,1}$ patch.
If $n=2$, it has no $C^1$ patch.
\end{theorem}

The two-dimensional cases are $\T_{0,5}$ and $\T_{1,2}$.
For $n=1$ the unit disc is a bounded realization.

Theorem~\ref{main} concerns regularity in all variables.
A Lipschitz graph without a $C^1$ patch can have smooth
sections at every value of a fixed complex coordinate.
This leads us to study transverse sections of $\partial D$.

\Needspace*{6\baselineskip}
Assume $n\ge2$. In holomorphic coordinates $(z,w)$ on an
ambient neighborhood of a boundary point, suppose that
\begin{equation}\label{graph}
 D=\{y>h(z,x)\},\qquad z=(\zeta,u),\qquad w=x+\ii y .
\end{equation}
Here $h$ is Lipschitz on a product $U\times V$ of open balls,
where $U\subset\Cplx$ and $V\subset\Cplx^{n-2}\times\R$.
For each $\zeta\in U$, the boundary section obtained by fixing
$\zeta$ is the graph of $h_\zeta(u,x)=h(\zeta,u,x)$ on $V$.
When $n=2$, $V$ is an interval and we omit $u$.

We do not assume that the derivatives of $h_\zeta$ with respect
to $(u,x)$, wherever they exist, vary continuously with $\zeta$.
A subset of $U$ is \emph{residual} if its complement is a
countable union of nowhere dense sets in $U$.

\begin{theorem}\label{sections}
Let $D$ be a bounded realization of $\T_{g,m}$, $n\ge2$.
Set $k=1$ if $n=2$ and $k=2$ if $n\ge3$.
In every chart \eqref{graph} there is a residual set $E\subset U$
such that, for each $\zeta\in E$, $h_\zeta$ is not $C^k$ on
any nonempty open ball in $V$.

If $n=2$, there is an absolute constant $c>0$, independent
of the realization and the chart, such that
\begin{equation}\label{absolute}
 \Lip_x h:=\sup_{\zeta\in U}\ \sup_{\substack{x,x'\in V\\ x\ne x'}}
       \frac{|h(\zeta,x)-h(\zeta,x')|}{|x-x'|}\ge c .
\end{equation}
\end{theorem}

The residual set may depend on the chart.

Liu and Pu~\cite[Corollaries~1.4 and~1.6]{LP} proved that
connected complete totally geodesic complex submanifolds of
Teichm\"uller spaces admit bounded realizations. In complex
dimension at least two they also ruled out locally convex
boundary points in every such realization.

\begin{corollary}\label{tot}
Let $N$ be a connected complex submanifold of a Teichm\"uller
space, complete and totally geodesic with respect to the
Teichm\"uller metric. If $n=\dim_\Cplx N\ge2$, then
Theorems~\ref{main} and~\ref{sections} hold for every bounded
realization of $N$. For $n=2$, the constant $c$ in
\eqref{absolute} can be chosen independently of $N$ and
the ambient Teichm\"uller space.
\end{corollary}

\begin{openquestion}
Can a bounded realization of a Teichm\"uller space of complex
dimension at least three have a $C^1$ boundary patch?
\end{openquestion}

Section~\ref{sec:compare} relates boundary values to the
Teichm\"uller distance. The local maximum principle in
Section~\ref{sec:proofs} and the Levi form estimates in
Section~\ref{sec:rank} give Theorem~\ref{main}.
Sections~\ref{sec:geometry} and~\ref{sec:con} treat degenerate
sections and boundary discs. We prove Theorem~\ref{sections}
and Corollary~\ref{tot} in Section~\ref{sec:sections}.
\par
\endgroup

\section{Boundary values and the Teichm\"uller distance}\label{sec:compare}

Let $\D$ be the unit disc and normalize the Kobayashi distance
by $k_\D(0,t)=\tanh^{-1}|t|$. By Royden's theorem
\cite[Chapter~7, Theorem~2]{Gardiner}, the Teichm\"uller distance
$d_\T$ equals $k_{\T_{g,m}}$.

Yeung~\cite[Theorem~1]{Yeung03} constructed a negative
plurisubharmonic exhaustion $\psi$ of $\T_{g,m}$. For any proper
holomorphic $G\colon\Omega\to\T_{g,m}$, the function
$-\log(-\psi\circ G)$ exhausts $\Omega$ and is plurisubharmonic.
Thus $\Omega$ is pseudoconvex.

Now let $D$ be bounded and let $G\colon D\to\T_{g,m}$ be a
holomorphic Kobayashi isometry. For arcs $p_t,q_t$ ending at
distinct points $p,q\in\partial D$, choose a linear form $L$
separating $p,q$ and rescale it so that $L(\overline D)\Subset\D$.
Schwarz--Pick gives
\begin{equation}\label{separate}
 \liminf_{t\downarrow0} d_\T\bigl(G(p_t),G(q_t)\bigr)
 =\liminf_{t\downarrow0} k_D(p_t,q_t)
 \ge k_\D\bigl(L(p),L(q)\bigr)>0 .
\end{equation}
Proposition~\ref{compare} gives a criterion for the image distance
to tend to zero under a general holomorphic map.

\subsection*{Rigidity in the Bers slice}

Here $n$ denotes the dimension of the target $\T_{g,m}$.
Fix $X\in\T_{g,m}$, $n\ge1$, and write $\mathcal B_R$ for the
ball of radius $R$ in the Bers norm. The Ahlfors--Weill and
Nehari bounds~\cite{AW,Nehari} for the Bers embedding $\beta_X$ give
\begin{equation}\label{bersnorm}
  \beta_X(X)=0,\qquad
  \mathcal B_{1/2}\subset\beta_X(\T_{g,m})\subset\mathcal B_{3/2}.
\end{equation}
For this normalization see \cite[\S3.1, Theorems~3.1--3.2]{GSurvey}
and \cite[proof of Proposition~1(d)]{Yeung}.

Choose columns $e_1,\ldots,e_n$ in the closed Bers unit ball
$\overline{\mathcal B}_1$ maximizing the absolute determinant.
Cramer's rule and the triangle inequality give
\[
   \|c\|_\infty\le\left\|\sum_{j=1}^n c_j e_j\right\|_{\rm Bers}
                      \le\|c\|_1 .
\]
In this basis put $B_X=2\beta_X/(3\sqrt n)$. For the Euclidean
unit ball $\B^n$ we obtain
\begin{equation}\label{squeeze}
 B_X(X)=0,\qquad r_0\B^n\subset B_X(\T_{g,m})\subset\B^n ,
 \qquad r_0=1/(3n) .
\end{equation}
Schwarz--Pick for the inverse on the inner ball gives
\begin{equation}\label{inv}
 d_{\T}(X,Y)\le \tanh^{-1}\!\left(\frac{|B_X(Y)|}{r_0}\right)
                    \quad\text{if } |B_X(Y)|<r_0 .
\end{equation}

Write $K_X=\overline{\beta_X(\T_{g,m})}$. Each $Q\in K_X$
has a normalized univalent developing map on the exterior disc
$\D_{\rm ext}=\{|z|>1\}\cup\{\infty\}$,
\begin{equation}\label{develop}
 f_Q(z)=z+\sum_{k\ge1} b_k(Q)\,z^{-k},\qquad S(f_Q)=Q ,
\end{equation}
where $S$ is the Schwarzian derivative. Univalence persists
under normalized limits. The coefficient of $z^{-k-3}$ in $S(f_Q)$
is $-k(k+1)(k+2)b_k$ plus a polynomial in $b_1,\ldots,b_{k-1}$.
Thus each $b_k$ is holomorphic in $Q$.

By the area theorem~\cite[p.~250]{Hubbard},
\begin{equation}\label{area}
 A(Q):=\sum_{k\ge1} k|b_k(Q)|^2
 =1-\frac{\operatorname{area}(\Cplx\setminus f_Q(\D_{\rm ext}))}{\pi}
 \le1 .
\end{equation}
The set $R_X=\{Q\in K_X:A(Q)=1\}$ is Borel since $A$ is a
limit of continuous functions.

Every totally degenerate point belongs to $R_X$. Indeed,
$f_Q(\D_{\rm ext})$ is then the whole region of discontinuity.
Its complement has area zero by the Ahlfors measure theorem
for finitely generated Kleinian groups~\cite[Theorem~0.5]{CG}.

Shiga~\cite[Theorem~5]{Shiga85} excludes positive-dimensional
complex submanifolds of $K_X$ through totally degenerate points.
We also need rigidity for ramified discs.

\begin{lemma}\label{rigid}
Every holomorphic disc in $K_X$ meeting $R_X$ is constant.
\end{lemma}
\begin{proof}
Reparametrize the disc $Q$ so that $Q(0)\in R_X$ and put
$a_k=b_k\circ Q$. Apply the mean value property and \eqref{area}
to the sum over $1\le k\le N$. Letting $N\to\infty$ by monotone
convergence gives, for $0<r<1$,
\begin{equation}\label{coeffmean}
 \sum_{k\ge1} k\int_0^{2\pi}
 |a_k(re^{\ii\theta})-a_k(0)|^2\,\frac{d\theta}{2\pi}
 \le 1-A(Q(0))=0 .
\end{equation}
All $a_k$ are constant, hence so is $Q$ by \eqref{develop}.
\end{proof}

\subsection*{Boundary values on a disc}

We use \eqref{graph} also for a general domain $\Omega$, with
$z$ denoting all complex coordinates other than $w$. Write $M$
for the graph of $h$. A \emph{boundary disc} is a holomorphic
map $\D\to M$.

A \emph{section} is obtained by fixing any subset of the
$z$ coordinates, possibly none. We use Lebesgue measure
in the remaining graph variables.

Let $G\colon\Omega\to\T_{g,m}$ be holomorphic. Suppose $G$
\emph{leaves compact sets along} $M$, i.e., $G(Z)$ leaves every
compact set in the target as $Z$ tends from inside to any point of $M$.

\begin{lemma}\label{agreelemma}
Put $F=\beta_X\circ G$. At almost every $p$ on each section,
$F$ has a nontangential limit $F^*(p)\in R_X$ in the $w$ variable and
\begin{equation}\label{agree}
           \lim_{t\downarrow0}F(q+\ii t e_w)=F^*(p)
\end{equation}
for all $q$ on a common boundary disc with $p$. Here $e_w$ is
the last coordinate vector.
\end{lemma}
\begin{proof}
Fix $z$. Join the endpoints of a smaller graph arc in the
$w$-plane by a rectifiable arc on the inner side to form a
Jordan curve.
A Riemann map preserves null sets and nontangential approach
almost everywhere~\cite[Chapters~3 and~6]{Pom}.

Fatou's theorem gives nontangential limits almost everywhere.
By Shiga~\cite[Theorem~5(a)(ii), p.~446]{Shiga}, almost every
limit is interior or totally degenerate. Escape excludes
interior limits, as in \cite[proof of Theorem~1.1]{Miyachi}.

Arc length on this graph is equivalent to $dx$. The vertical
trace is measurable and $R_X$ is Borel. Thus Fubini gives
\begin{equation}\label{good}
        F^*(p)\in R_X \qquad\text{for a.e. }p\text{ on each section}.
\end{equation}
Fix such a $p$. Reparametrize a boundary disc through $p,q$
so that $p=\gamma(0)$ and $q=\gamma(\xi_0)$. For $|\xi_0|<r<1$ put
\[
         F_t(\xi)=F\bigl(\gamma(\xi)+\ii t e_w\bigr),\qquad |\xi|<r .
\]
By Montel's theorem~\cite[p.~35]{ABR} the family is normal.
Each limit as $t\downarrow0$ is a disc in $K_X$ through $F^*(p)$,
hence constant by Lemma~\ref{rigid}. Evaluation at $\xi_0$
proves \eqref{agree}.
\end{proof}

\subsection*{Rescaling one section}

Center a section at $p=0$, and write $s=(z,x)\in\Cplx^\ell\times\R$
for its graph coordinates. We allow $\ell=0$. Assume $h$ is
differentiable at zero and zero is a Lebesgue point of $Dh$. Put
\begin{equation}\label{tangent}
      h(s)=a(z)+b x+o(|s|),\qquad \omega=1+\ii b ,
\end{equation}
where $a$ is real linear. Choose a complex linear form $L$ with
$\Im L=a/(1+b^2)$ and set
\begin{equation}\label{halfspace}
 W(z,w)=w/\omega-L(z),\qquad
 \lambda(s)=W\bigl(z,x+\ii(a(z)+b x)\bigr).
\end{equation}
Then $\lambda$ is real valued with $\lambda(0,x)=x$.
The ray $R_p(t)=(0,\ii t\omega)$ enters transversely at height
$(1+b^2)t+o(t)$ above the graph. Write $f^*$ for the vertical trace.

\begin{lemma}\label{weaklemma}
For holomorphic maps $F_j$ from the inner side of a fixed
section chart to $\B^n$ and $t_j\downarrow0$, set
\begin{equation}\label{magnify}
 f_j(z,w)=F_j(t_jz,t_jw),\quad
 w_j(s)=x+\ii t_j^{-1}h(t_js),\quad
 g_j(s)=f_j^*(z,w_j(s)).
\end{equation}
Some subsequence of $f_j$ converges locally uniformly on $\Im W>0$
to a bounded holomorphic map $A(W)$. Along any such subsequence,
\begin{equation}\label{weak}
            g_j\ \overset{*}{\rightharpoonup}\ A^*\circ\lambda
                     \quad\text{in }L^\infty_{\mathrm{loc}}(ds).
\end{equation}
\end{lemma}
\begin{proof}
Each compact subset of $\Im W>0$ eventually lies in the rescaled
domains. A subsequential limit exists by Montel and depends only
on $W$ by Liouville's theorem.

Let $\phi\in C_c^1(\Cplx^\ell\times\R)$. For $0<v\le1$ and $j$
large put
\[
 I_j(v)=\int f_j(z,w_j(s)+\ii v)\,\partial_x w_j(s)\,\phi(s)\,ds .
\]
Fatou and Fubini give the trace almost everywhere. Thus
$I_j(0)$ exists by bounded convergence. Holomorphy in $w$ and integration by parts in $x$ give
\begin{equation}\label{traceerr}
 \begin{aligned}
 I'_j(v)&=-\ii\int f_j(z,w_j(s)+\ii v)\,\partial_x\phi(s)\,ds,\\
 |I_j(v)-I_j(0)|&\le v\|\partial_x\phi\|_1 .
 \end{aligned}
\end{equation}

The Lebesgue point condition gives
$\partial_x w_j\to\omega$ in $L^1_{\mathrm{loc}}$. Hence
$\partial_x w_j$ can be replaced by $\omega$ with error $o(1)$
uniform in $0\le v\le1$. For fixed $v>0$,
\[
 \lim_{j\to\infty} I_j(v)
   =\omega\int A(\lambda(s)+\ii v/\omega)\phi(s)\,ds .
\]
Since $\Im(\ii/\omega)>0$ and $\lambda(0,x)=x$, the approach
is nontangential at almost every $\lambda(s)$. Let $v\downarrow0$,
use \eqref{traceerr} and divide by $\omega$. Density in $L^1$
gives \eqref{weak}.
\end{proof}

\subsection*{Poisson averages}

Put $N=2\ell+1$. Let $P$ be the Poisson kernel at height one,
\[
 P(s)=c_N(1+|s|^2)^{-(N+1)/2},\qquad \int_{\R^N}P(s)\,ds=1 .
\]
We use the Euclidean norm for linear forms and extend integrands
by zero off their domains.

\begin{lemma}\label{average}
In Lemma~\ref{weaklemma}, let $\sigma$ be bi-Lipschitz between
neighborhoods of zero in $\R^N$, with $\sigma(0)=0$. Suppose
$T=D\sigma(0)$ exists and zero is a Lebesgue point of $D\sigma$.
For $\sigma_j(s)=t_j^{-1}\sigma(t_js)$ we have
\begin{equation}\label{averagetrace}
 \int_{\R^N} g_j(\sigma_j(s))P(s)\,ds
      = F_j\bigl(R_p(t_j\|\lambda\circ T\|)\bigr)+o(1).
\end{equation}
\end{lemma}
\begin{proof}
The lower Lipschitz bound makes $T$ invertible and, for each
$\phi\in C_c^1(\R^N)$ and large $j$, keeps both supports in a
fixed compact subset of the rescaled chart. Changing variables gives
\begin{equation}\label{push}
 \left|\int \bigl(g_j(\sigma_j(s))-g_j(Ts)\bigr)\phi(s)\,ds\right|
 \le\int\left|\phi(s)-\phi(T^{-1}\sigma_j(s))
                \frac{|\det D\sigma_j(s)|}{|\det T|}\right|ds .
\end{equation}
On this compact set $\sigma_j\to T$ uniformly and $D\sigma_j\to T$ in $L^1$
with a uniform $L^\infty$ bound. Hence the left side of \eqref{push}
tends to zero, also for $P$ by $L^1$ approximation with error
at most $2\|P-\phi\|_1$.

Pass to a subsequence as in Lemma~\ref{weaklemma}.
Put $\mu=\lambda\circ T$. By \eqref{weak} and integrability of $P$,
\[
 \begin{aligned}
 \lim_{j\to\infty}\int g_j(Ts)P(s)\,ds
   &=\int A^*(\mu(s))P(s)\,ds\\
   &=\frac1\pi\int_{\R}\frac{A^*(\|\mu\|x)}{1+x^2}\,dx
     =A(\ii\|\mu\|).
 \end{aligned}
\]
The second equality follows by rotating $\mu$ to the first coordinate
and scaling the other coordinates by $\sqrt{1+x^2}$. The last
is the Poisson formula~\cite[Theorems~7.17(b) and~7.28]{ABR}.

Since $W(R_p(t))=\ii t$, the point evaluation in
\eqref{averagetrace} tends to $A(\ii\|\mu\|)$ on the same
subsequence. Every subsequence admits such a further subsequence,
which proves \eqref{averagetrace}.
\end{proof}

\subsection*{Comparing several sections}

\begin{proposition}\label{compare}
Let $G$ be as in Lemma~\ref{agreelemma}. Take disjoint open pieces
$S_1,\ldots,S_b$ of sections of equal dimension and bi-Lipschitz
homeomorphisms $\tau_\nu\colon S_1\to S_\nu$, with $b\ge2$ and
$\tau_1=\id$. Let $E\subset S_1$ be measurable of positive measure.
For each $p\in E$ and each $\nu$, suppose $p$ and $\tau_\nu(p)$
lie on a common boundary disc.

For almost every $p\in E$ there are inward rays $p^\nu_t$
transverse to $S_\nu$ at $p^\nu=\tau_\nu(p)$ within the
respective complex sections, such that
\begin{equation}\label{two}
 \lim_{t\downarrow0}\max_{\mu,\nu}
       d_{\T}\bigl(G(p^\mu_t),G(p^\nu_t)\bigr)=0 .
\end{equation}
The ray $p^1_t$, including its speed, depends only on $p$ and $S_1$.
\end{proposition}
\begin{proof}
Write $\sigma_\nu$ for $\tau_\nu$ in graph coordinates centered
at $p$ and $p^\nu$. By Rademacher's theorem and Lebesgue differentiation,
almost every $p\in E$ is a density point where
Lemmas~\ref{weaklemma} and~\ref{average} apply on all sections.
Here each $\tau_\nu^{-1}$ preserves null sets.

Identify $E$ with its image in the centered coordinates at $p$.
Use a subscript $\nu$ for the data in \eqref{halfspace}. Set
\begin{equation}\label{rays}
 p^\nu_t=R_{p^\nu}\bigl(t\|\lambda_\nu\circ D\sigma_\nu(0)\|\bigr),
 \qquad p^1_t=R_p(t\|\lambda_1\|).
\end{equation}
With the rays fixed, let $t_j\downarrow0$ and set
$X_j=G(p^1_{t_j})$, $F_j=B_{X_j}\circ G$. Denote the trace
in \eqref{magnify} for section $S_\nu$ by $g_{\nu,j}$.
For each $j$, Lemma~\ref{agreelemma} and the linear
normalization of $\beta_{X_j}$ give
\[
 g_{\nu,j}\bigl(t_j^{-1}\sigma_\nu(t_js)\bigr)=g_{1,j}(s)
                    \qquad\text{for a.e. }s\in t_j^{-1}E .
\]
The null set may depend on $j$. Since $p$ is a density point,
the complement of $t_j^{-1}E$ has Poisson mass $o(1)$.
Applying \eqref{averagetrace} on each section gives
\[
 F_j(p^\nu_{t_j})=\int g_{1,j}(s)P(s)\,ds+o(1)
                = F_j(p^1_{t_j})+o(1)=o(1).
\]
Now \eqref{inv} and the triangle inequality give \eqref{two}.
By \eqref{rays}, $p_t^1$ depends only on $S_1$ and $p$.
\end{proof}

\section{The local maximum principle}\label{sec:proofs}

For closed surfaces, local strict convexifiability rules out
strongly pseudoconvex points
\cite[remark after Theorem~1.1]{GS}, \cite[Theorem~1.15]{PW}.
We need a maximum principle on Lipschitz graphs that also
applies to punctured surfaces.

In a chart as in \eqref{graph} write $\rho=h(z,x)-y$.
For an open set $Q$ relatively compact in the chart and meeting
the domain, consider the inequality
\begin{equation}\label{mp}
 \sup_{\{\rho<0\}\cap Q}H
    \le\max_{\{\rho\le0\}\cap\partial Q}H
\end{equation}
for real pluriharmonic $H$ near $\overline Q$.
For the two-dimensional argument we need a larger class of tests.

\subsection*{The maximum principle on a graph}

Let $D$ be a bounded realization of a complex manifold $\X$.
Consider the following conditions on $\X$.
\begin{enumerate}
\setlength{\itemsep}{0pt}\setlength{\parsep}{0pt}
\renewcommand{\labelenumi}{\textup{(\roman{enumi})}}
\item the Kobayashi distance $k_{\X}$ is proper,
\item $\Aut(\X)$ has no nontrivial continuous one-parameter subgroup,
\item every bounded continuous $\Aut(\X)$-invariant plurisubharmonic
      function on $\X$ is constant.
\end{enumerate}

Throughout this subsection assume \textup{(i)--(iii)}.
For real $f$ continuous on $\overline D\cap\overline Q$ and
plurisubharmonic on $D\cap Q$, the required inequality is

\begin{equation}\label{max}
                \sup_{D\cap Q}f\le\max_{\overline D\cap\partial Q}f .
\end{equation}

We use the invariant supremum from the proof of
\cite[Lemma~6.3]{KLW}. A quadratic perturbation forces the
limiting map to be constant even if $f$ has several maxima.

\begin{lemma}\label{collapse}
If \eqref{max} fails, a sequence in $\Aut(D)$ converges locally
uniformly to a point of $\partial D\cap Q$.
\end{lemma}
\begin{proof}
Choose $c$ strictly between the two sides of \eqref{max}.
Extend $v=\max\{f-c,0\}$ by zero outside $Q$. Then $v$ is
continuous on $\overline D$ and plurisubharmonic on $D$. Set
\[
 u(Z)=v(Z)+\eps|Z|^2,\qquad
 U(Z)=\sup_{\gamma\in\Aut(D)}u(\gamma Z).
\]
For small $\eps>0$ all maxima of $u$ lie in $Q$, hence
on $\partial D\cap Q$ by strict plurisubharmonicity.

Cauchy's estimates and uniform continuity of $u$ give local
equicontinuity of the functions $u\circ\gamma$. Hence $U$ is
continuous and plurisubharmonic by the submean inequality.
Since $U$ is invariant, \textup{(iii)} gives $U\equiv\sup_D u$.

Fix $o\in D$ and choose $\gamma_j$ with $u(\gamma_j o)\to\sup_Du$.
On a ball $B\Subset D$ centered at $o$, the submean inequality
for $v\circ\gamma_j$ and the mean value property of $\gamma_j$ give
\begin{equation}\label{variance}
 \frac{\eps}{|B|}\int_B|\gamma_j(Z)-\gamma_j(o)|^2\,dV
 \le \sup_D u-u(\gamma_j o).
\end{equation}
Montel's theorem gives a subsequential limit. By \eqref{variance}
it is constant on $B$, hence on $D$. Its value maximizes $u$
and therefore lies in $\partial D\cap Q$.
\end{proof}

Fix a bounded realization $D_0$ of $\X$. Write
\[
 K=\overline B_{r_*}(o)\Subset D_0,\qquad
 0<\delta<r_*/10,\qquad
 \Pi=\{\lambda\in\Cplx:\Re\lambda>0\}.
\]

\begin{lemma}\label{flow}
There is no holomorphic family of self-maps $L_\lambda$ of $D_0$,
$\lambda\in\Pi$, satisfying
\begin{equation}\label{semigroup}
 L_\lambda\circ L_\mu=L_{\lambda+\mu},\qquad
                  \max_K|L_1-\id|=\delta .
\end{equation}
\end{lemma}
\begin{proof}
Cauchy's estimate gives $\|dL_1(o)-I\|\le\delta/r_*<1$.
Thus $L_1(D_0)$ contains a nonempty open set.

As $\lambda\to\ii b$ in $\Pi$, $b\in\R$, we have
\[
 L_\lambda(L_1(o))=L_{\lambda+1}(o)\longrightarrow L_{1+\ii b}(o)\in D_0 .
\]
Schwarz--Pick bounds the distance from $L_\lambda(Z)$ to
$L_\lambda(L_1(o))$ uniformly for $Z$ in a compact subset.
Properness of $k_{D_0}$ gives subsequential limits in $D_0$.
Each limit $U_b$ satisfies
\begin{equation}\label{imaginary}
             U_b\circ L_\mu=L_{\mu+\ii b}\qquad(\mu\in\Pi).
\end{equation}
Taking $\mu=1$ determines $U_b$ on an open set, hence uniquely.
The same compactness and uniqueness give continuity in $b$.

On $L_1(D_0)$, hence on $D_0$, \eqref{imaginary} gives
\[
             U_0=\id,\qquad U_b\circ U_c=U_{b+c}.
\]
By \textup{(ii)}, $U_b=\id$. Thus $L_{\mu+\ii b}=L_\mu$, so
holomorphy makes the family constant. Now $L_1\circ L_1=L_1$,
hence $L_1$ fixes an open set. The identity theorem contradicts
\eqref{semigroup}.
\end{proof}

\Needspace*{8\baselineskip}
In any dimension $\Lip_x h=\sup_z\Lip(h(z,\cdot))$, as in
\eqref{absolute}.
We use the translations of Kuai, Liu and
Wu~\cite[proof of Proposition~7.2]{KLW}.

\begin{lemma}\label{translations}
Suppose a sequence of biholomorphisms $D_0\to D$
converges locally uniformly to a point of the graph. Let $K\subset V\Subset D_0$
with $V$ open. For $R>1$ and $0<\theta<\pi/2$ with
$(\Lip_x h)\tan\theta<1$, put
\[
           S=\{\lambda:0<|\lambda|<R,\ |\arg\lambda|<\theta\}.
\]
There is a holomorphic map $L\colon S\times V\to D_0$ satisfying
\eqref{semigroup} wherever both sides are defined.
\end{lemma}
\begin{proof}
In chart coordinates translate $w$ by $\ii\lambda$ and denote
the resulting map by $T_\lambda$. The height above the graph
increases by at least
\[
            \Re\lambda-(\Lip_x h)|\Im\lambda|>0 \qquad(\lambda\in S).
\]
Hence $T_{a\lambda}$ maps $\overline D$ near the limit point $q$
into $D$ for all $\lambda\in S$ and $0<a\le t$, with $t>0$ small.

Since $T_t(q)\ne q$, choose a biholomorphism $A$ in the sequence
with $A(\overline V)$ in this neighborhood and $T_t(A(o))\notin A(K)$.
Then $|A^{-1}T_t A(o)-o|>r_*$. By continuity some
$0<a<t$ gives
\[
 L_\lambda=A^{-1}T_{a\lambda}A,\qquad
                 \max_{Z\in K}|L_1(Z)-Z|=\delta .
\]
The composition law follows by addition of translations.
\end{proof}

\begin{proposition}\label{maximum}
Under \textup{(i)--(iii)}, there exists
$\ell_{\X}>0$ such that \eqref{max} holds in every Lipschitz
graph chart with $\Lip_x h<\ell_{\X}$ on any bounded realization
of $\X$.
\end{proposition}
\begin{proof}
Suppose \eqref{max} fails on realizations $D_j$ with
$\Lip_x h_j<1/j$. Compose the automorphisms of
Lemma~\ref{collapse} with a biholomorphism $D_0\to D_j$.
Take open sets $K\subset V_j\Subset V_{j+1}$ with $V_j\uparrow D_0$.
Apply Lemma~\ref{translations} with $R=j+1$ and $\theta=\arctan j$.
The resulting maps $L_j\colon S_j\times V_j\to D_0$ are defined
on an exhaustion of $\Pi\times D_0$.

Enclose any compact $A\subset\Pi\times D_0$ and $(1,o)$ in a
connected finite union of balls $W\Subset\Pi\times D_0$.
Eventually $W\subset S_j\times V_j$, so Schwarz--Pick bounds
$k_{D_0}(L_j(1,o),L_j(a))$ by $k_W((1,o),a)$ uniformly on $A$.
Since $L_j(1,o)\in K$, \textup{(i)} keeps $L_j(A)$ in a fixed
compact subset of $D_0$.

Montel gives a locally uniform subsequential limit
$L\colon\Pi\times D_0\to D_0$. For fixed $(\mu,Z)$, the points
$L_j(\mu,Z)$ stay in a compact set eventually contained in $V_j$,
so we may pass to the limit in
\[
              L_j(\lambda,L_j(\mu,Z))=L_j(\lambda+\mu,Z).
\]
The normalization on $K$ also passes to the limit, contradicting
Lemma~\ref{flow}.
\end{proof}

\subsection*{Quadratic contact}

Suppose a graph has a horizontal tangent plane at the origin
and admits a second order Taylor expansion there. In coordinates
$(z,W)$ with $t=\Re W$, write the expansion as
\begin{equation}\label{quadratic}
 \Im W=\mathcal L(z,\bar z)+\Re P_2(z)+t\Re L_1(z)+b_2t^2
                      +o(|z|^2+t^2).
\end{equation}
Here $\mathcal L$ is Hermitian, $P_2$ is holomorphic quadratic
and $L_1$ is complex linear. For $\tau\in\R$ put
\begin{equation}\label{convexchange}
 \widehat W=W-\ii P_2(z)-\ii WL_1(z)+\ii(\tau-b_2)W^2.
\end{equation}
Since $\Im W=O(|z|^2+t^2)$ on the graph, the new expansion is
\begin{equation}\label{normaljet}
 \Im\widehat W=\mathcal L(z,\bar z)+\tau(\Re\widehat W)^2
                       +o\bigl(|z|^2+(\Re\widehat W)^2\bigr).
\end{equation}

\begin{corollary}\label{mpchart}
Under \textup{(i)--(iii)}, \eqref{mp} holds locally wherever
$h_x$ exists and is continuous. On a $C^1$ patch, the Levi
form at a point of second order Taylor expansion cannot be
positive definite. In particular, $\partial D$ has no strongly
pseudoconvex point.
\end{corollary}
\begin{proof}
Rotate $w'=e^{-\ii\theta}w$ with $\tan\theta=h_x$ at the center,
$|\theta|<\pi/2$. On the graph,
\[
 \frac{\partial x'}{\partial x}=\cos\theta+h_x\sin\theta,\qquad
 h'_{x'}=\frac{h_x\cos\theta-\sin\theta}{\cos\theta+h_x\sin\theta}.
\]
The factor $\cos\theta+h_x\sin\theta$ stays positive and
bounded away from zero, so the projection preserves the side
and gives a Lipschitz graph. Its $x'$ slope vanishes at the center. Proposition~\ref{maximum} applies on a smaller
product. Pulling back gives \eqref{mp}.

At a point of quadratic expansion on a $C^1$ patch, flatten
the tangent plane. If $\mathcal L>0$, take $\tau=1$ in
\eqref{normaljet}. Then on the graph
\[
 \Im\widehat W\ge c\bigl(|z|^2+(\Re\widehat W)^2\bigr)
\]
for some $c>0$. On a small ball the pluriharmonic function
$-\Im\widehat W$ has supremum zero inside the domain and is
strictly negative on the part of the sphere in $\overline D$.
This contradicts \eqref{mp}, which is invariant under local
biholomorphisms.
\end{proof}

\subsection*{Analytic discs}

\begin{lemma}\label{inside}
Let $\rho=h(z,x)-y$ define a locally pseudoconvex Lipschitz graph.
For every sufficiently small analytic disc $f$ in the chart,
continuous on $\overline\D$,
\[
 \rho\circ f\le0\ \text{on }\partial\D
       \quad\Longrightarrow\quad
 \rho\circ f\le0\ \text{on }\overline\D .
\]
If the boundary inequality is strict, so is the conclusion.
\end{lemma}
\begin{proof}
If either assertion fails, $b=\max_{\overline\D}\rho\circ f$
satisfies $b\ge0$ and $b>\max_{\partial\D}\rho\circ f$.
Translate by $\ii t e_w$ for $t>b$ close to $b$. Then
\[
     \rho(f+\ii t e_w)=\rho(f)-t\le b-t<0 .
\]
The circles remain in a compact subset of the inner side,
while a point of the disc approaches the graph as $t\downarrow b$.
This contradicts the maximum principle for a plurisubharmonic
exhaustion of a fixed pseudoconvex neighborhood on that side.
\end{proof}

We adapt the contraction argument in \cite[Lemma~5.1]{KLPW}
to data that are $1/2$-H\"older in the base variable.
We use the scalar equation below and the vector equation for
conormals in Section~\ref{sec:con}.

Let $H$ be $\R^N$-valued near $(0,a_0)\in\Cplx\times\R^N$ with
\begin{equation}\label{holder}
 |H(\zeta,X)-H(\zeta',X')|
 \le c|X-X'|+C|\zeta-\zeta'|^{1/2},\qquad 0\le c<1 .
\end{equation}

\begin{lemma}\label{bishop}
Under \eqref{holder}, for small $r>0$ and $a$ near $a_0$ there
is a unique holomorphic disc $Z_a$ in the chart, continuous
on $\overline\D$, with
\begin{equation}\label{attach}
 \Re Z_a(0)=a,\qquad
 \Im Z_a(\xi)=H(r\xi,\Re Z_a(\xi))\quad (|\xi|=1).
\end{equation}
Moreover, with $C_1$ independent of $r,a,a'$,
\begin{equation}\label{parameter}
 \begin{aligned}
 \sup_{\overline\D}|Z_a-a-\ii H(0,a)|&\le C_1\sqrt r,\\
 |\Re Z_a(\xi)-\Re Z_{a'}(\xi)-(a-a')|&\le C_1|\xi|\,|a-a'|
                        \qquad (|\xi|\le1/2).
 \end{aligned}
\end{equation}
\end{lemma}
\begin{proof}
Extend $H$ in $X$ by projection onto a closed ball about $a_0$,
preserving \eqref{holder}. Write $\mathcal H$ for the circle Hilbert
transform with multiplier $-\ii\operatorname{sgn}(j)$. The real
boundary values satisfy Bishop's equation~\cite{Bishop}
\begin{equation}\label{liftbishop}
           X_a=a-\mathcal H[H(re^{\ii\theta},X_a)] .
\end{equation}
The transform has norm one on $L^2$ and is bounded on $L^4$.
By interpolation, $cM<1$ for some $p>2$, where $M$ is its $L^p$
operator norm. With normalized arc length, \eqref{liftbishop}
has a unique solution in $L^p$ by contraction. The same
contraction estimate gives uniqueness for any two solutions
in the original chart.

Subtract the equations for means $a,a'$ after rotating the
first one by $\tau$. We obtain
\begin{equation}\label{rotation}
 (1-cM)\|X_a(\cdot+\tau)-X_{a'}\|_p
      \le |a-a'|+CM\sqrt r\,|\tau|^{1/2}.
\end{equation}
Let $M_tX(\theta)$ be the average over $[\theta,\theta+t]$.
With $a'=a$, H\"older's inequality gives
\[
 \|M_{t/2}X_a-M_tX_a\|_\infty
 \le C_p t^{-1/p}\|X_a(\cdot+t/2)-X_a\|_p
 \le C'\sqrt r\,t^{1/2-1/p}.
\]
Sum over $t=2\pi\,2^{-j}$ starting at $M_{2\pi}X_a=a$.
Since $1/2-1/p>0$, the averages converge uniformly to a continuous
function equal to $X_a$ almost everywhere by Lebesgue differentiation.
Thus $\|X_a-a\|_\infty\le C''\sqrt r$, so $X_a$ stays in the
original ball for small $r$.

By \eqref{liftbishop}, $X_a+\ii H(re^{\ii\theta},X_a)$ has no
negative Fourier modes. Its holomorphic extension $Z_a$ satisfies
\eqref{attach} and the first bound in \eqref{parameter} by the
maximum principle.

Taking $\tau=0$ in \eqref{rotation} and using \eqref{holder}
gives $\|Z_a-Z_{a'}\|_p\le C'|a-a'|$ on the circle.
Cauchy's formula yields
\[
 \sup_{|\xi|\le1/2}|Z'_a(\xi)-Z'_{a'}(\xi)|\le C_1|a-a'| .
\]
Integration from $0$ to $\xi$ completes the proof.
\end{proof}

\subsection*{The slope in dimension two}

\begin{lemma}\label{trapped}
Suppose a locally pseudoconvex Lipschitz graph in $\Cplx^2$ satisfies
\eqref{max}. Let $f$ be holomorphic on $r\D$ and continuous on
its closure. If the graph of $f$ is sufficiently small and lies
in $\partial D$ on $|\zeta|=r$, then it lies in $\partial D$
on the whole disc.
\end{lemma}
\begin{proof}
Lemma~\ref{inside} places the graph in $\overline D$. Set
\begin{equation}\label{tubedef}
 m=\max_{|\zeta|\le r}
       \{\Im f(\zeta)-h(\zeta,\Re f(\zeta))\}.
\end{equation}
Suppose $m>0$. Write $L=\Lip_x h$ and take
$A=1+(1+L^2)^{-1/2}$, so that $\sqrt{1+L^2}(A-1)<A$.
Consider the tube and the function
\begin{equation}\label{poletube}
 Q=\{|\zeta|<r,\ |w-f(\zeta)|<2Am\},\qquad
 P=w-f(\zeta)+\ii Am .
\end{equation}
For small graphs $\overline Q$ lies in the chart.

Write $w-f(\zeta)=u+\ii v$. On $\overline D\cap\overline Q$
the Lipschitz bound and attachment on the circle give
\begin{equation}\label{pole}
 \sqrt{1+L^2}\,|P|\ge v+Am+L|u|
 \ge\begin{cases}
 (A-1)m & (|\zeta|<r),\\
 Am & (|\zeta|=r).
 \end{cases}
\end{equation}
On the other wall $|w-f(\zeta)|=2Am$ we have $|P|\ge Am$.

At a maximizer $\zeta_*$ in \eqref{tubedef}, the point
$(\zeta_*,f(\zeta_*)-\ii m)$ belongs to $\partial D\cap Q$
and satisfies $|P|=(A-1)m$. By \eqref{pole}, $|1/P|$ is continuous
on $\overline D\cap\overline Q$ and plurisubharmonic on $D\cap Q$.
Approach the point from $D\cap Q$ and apply \eqref{max} to obtain
\begin{equation}\label{polecontradiction}
 \frac1{(A-1)m}\le \sup_{D\cap Q}|1/P|
        \le\max_{\overline D\cap\partial Q}|1/P|
        \le\frac{\sqrt{1+L^2}}{Am}<\frac1{(A-1)m}.
\end{equation}
Hence $m=0$.
\end{proof}

In higher dimensions a tube in a two-dimensional section is
not open in the full domain, as required in \eqref{max}.

\begin{proposition}\label{low}
Let $D$ be a bounded realization of a complex surface $\X$
satisfying \textup{(i)--(iii)}. Suppose $D$ admits a proper
holomorphic Kobayashi isometry into a Teichm\"uller space.
In every Lipschitz boundary chart of $D$,
\begin{equation}\label{slope}
       \Lip_x h\ge c_{\X},\qquad c_{\X}=\min\{1,\ell_{\X}\}.
\end{equation}
\end{proposition}
\begin{proof}
Suppose $\Lip_x h<c_{\X}$ and center the chart at the origin.
Proposition~\ref{maximum} gives \eqref{max}. Since $\Lip_x h<1$,
Lemma~\ref{bishop} applies with $H=h$. For $s$ in a small
real interval, Lemma~\ref{trapped} puts the graphs of
$f_s(\zeta)=Z_s(\zeta/r)$ in $\partial D$. In particular,
$f_s(0)=s+\ii h(0,s)$.

For fixed small $\xi\ne0$, \eqref{parameter} gives
\[
 \tfrac12|s-s'|
  \le|\Re f_s(r\xi)-\Re f_{s'}(r\xi)|\le\tfrac32|s-s'|.
\]
The discs thus pair open arcs in the sections at $0$ and $r\xi$
by a bi-Lipschitz map. Proposition~\ref{compare} gives two
rays whose image distance tends to zero, contrary to
\eqref{separate}.
\end{proof}

\subsection*{Passage to moduli space}

For a closed irreducible algebraic subvariety $Z$ of the moduli
space $\mathcal M_{g,m}$, a \emph{lift} is an irreducible component
of its inverse image in $\T_{g,m}$.

\begin{lemma}\label{descent}
On a smooth lift of $Z$, every bounded continuous plurisubharmonic
function invariant under the stabilizer of the lift in the mapping
class group is constant.
\end{lemma}
\begin{proof}
Over a smooth dense Zariski open set $Z^\circ$, the lift is a
covering with transitive stabilizer on each fiber
\cite[Lemma~2.1]{LP}. Invariance gives a function on $Z^\circ$.
Local holomorphic inverse branches of the covering show that
the descended function is plurisubharmonic.

Choose a smooth projective compactification of $Z^\circ$ with
boundary divisor. Local boundedness above gives a plurisubharmonic
extension across the divisor, as in
\cite[proof of Lemma~8.10]{LP}. The maximum principle makes the
extension constant, and continuity gives constancy on the lift.
\end{proof}

\section{The \texorpdfstring{$C^{1,1}$}{C1,1} boundary obstruction}\label{sec:rank}

Let $G\colon D\to\T_{g,m}$ be biholomorphic, with $D$ bounded
and $n\ge2$. On a $C^{1,1}$ boundary graph $M$ the gradient
$Dh$ is differentiable almost everywhere. At such a point
the quadratic expansion of $\rho=h-y$ defines the Levi form.

This form is semipositive wherever the expansion exists.
Indeed, flatten the tangent plane and use \eqref{normaljet}
with $\tau=0$. In a negative complex direction a small disc in
$\{\widehat W=0\}$ would have its circle in $D$ and its center
on $M$. This contradicts Lemma~\ref{inside}, since $D$ is
pseudoconvex.

Assume for the next three lemmas that the essential maximum
Levi rank on $M$ is $r\le n-2$. Put $k=n-1-r$.
The boundary identity for a fixed Bers embedding will give an
interior estimate uniform in the center.

\subsection*{The boundary identity}

Let $d^c=\ii(\bar\partial-\partial)/2$. On the graph put
\[
 \beta=\frac{\ii}{2}\sum_{j=1}^{n-1}dz_j\wedge d\bar z_j,\qquad
 \theta=\frac{2\,d^c\rho|_M}{1+h_x^2}
       =dx+\frac{h_x\,d_z h-d_z h\circ J}{1+h_x^2},
\]
where $J$ is multiplication by $\ii$ and $d_z$ uses the real
coordinates of $z$. We differentiate ambient functions before
pulling their differentials back to the graph. On graph forms
$d$ acts in $(z,x)$.

The $z$ projection identifies the complex tangent $\ker\theta$
with $\Cplx^{n-1}$, inducing a metric and a complex structure $J_M$.
Extend $J_M$ by zero on $\partial_x$. Orient $M$ by
$d\nu=\theta\wedge\beta^{n-1}$. Define
\begin{equation}\label{formT}
 T=\theta\wedge(d\theta)^r\wedge\beta^{k-1},\qquad
 \alpha=\partial_x\theta=\iota_{\partial_x}d\theta .
\end{equation}
On $\ker\theta$ the Hermitian form $v\mapsto d\theta(v,J_Mv)$
is a positive multiple of the Levi form. This follows by
differentiating $2d^c\rho/(1+h_x^2)$ on complex tangents.
Since $\theta(\partial_x)=1$, the form $d\theta-\theta\wedge\alpha$
annihilates $\partial_x$ and has real rank at most $2r$.
Its $(r+1)$-st power vanishes. Hence
\begin{equation}\label{formdT}
 dT=(d\theta)^{r+1}\wedge\beta^{k-1}=-(r+1)\alpha\wedge T.
\end{equation}
The product rule in distributions follows by mollifying the
Lipschitz form $\theta$. Its first derivatives converge locally
in every finite $L^p$ with a common $L^\infty$ bound.

\begin{lemma}\label{traceidentity}
Fix $X\in\T_{g,m}$. For each component $f$ of $B_X\circ G$,
the vertical trace $f^*$ satisfies
\begin{equation}\label{exacttrace}
                         d(f^* T)=f^* dT
\end{equation}
in distributions on the graph. Both products are scalar
multiplication by the trace.
\end{lemma}
\begin{proof}
Work on a smaller graph chart. For $q\in M$ and small $t>0$,
set $q_t=q+\ii t e_w$ and $f_t(q)=f(q_t)$.
In the unscaled coordinates of
\eqref{develop} put
\[
 b_{j,t}(q)=b_j(\beta_X(G(q_t))),\qquad
 A_t=(\sqrt j\,b_{j,t})_{1\le j\le\lfloor1/t\rfloor},
 \qquad u_t=|A_t|^2 .
\]
Write $F=\beta_X\circ G$. For every fixed $N$,
\eqref{area} and Lemma~\ref{agreelemma} give almost everywhere
\[
 \sum_{j=1}^{N} j|b_j(F^*(q))|^2
       \le\liminf_{t\downarrow0}u_t(q)
       \le\limsup_{t\downarrow0}u_t(q)\le1 .
\]
By \eqref{good} the sum tends to one as $N\to\infty$.
Thus $u_t\to1$ almost everywhere.

At rank $r$, let $\mu$ be the product of the positive eigenvalues
of $v\mapsto d\theta(v,J_Mv)$ in the induced metric. Put $\mu=0$
at smaller rank and $\mu=1$ if $r=0$.
Denote the complex null space at $q$ by $\mathcal N_q$.
Write $D_{\mathcal N}$ for the differential restricted to
$\mathcal N_q$, with the Hilbert--Schmidt norm, translating
vectors from $q$ to $q_t$. In a unitary frame diagonalizing the Levi form we have,
for some $c>0$,
\begin{equation}\label{energy}
 \begin{aligned}
 dd^c u_t\wedge T&=c\,\mu |D_{\mathcal N} A_t|^2\,d\nu,\\
 |du_t\wedge T|+|d^c u_t\wedge T|&\le C\mu |D_{\mathcal N} A_t| .
 \end{aligned}
\end{equation}
At rank $r$, $(d\theta)^r$ uses all the positive directions
and $\beta^{k-1}$ leaves one null line at a time. At lower rank
$T$ vanishes. The constants are
independent of the number of coefficients, since $|A_t|\le1$.
For scalar $g$ the same calculation gives
$|dg\wedge T|\le C\mu |D_{\mathcal N}g|$.

For a real smooth cutoff $\chi$ supported in the chart, Stokes'
formula and \eqref{formdT} give
\begin{equation}\label{stokes}
 \int\chi^2 dd^c u_t\wedge T
   =\int d^c u_t\wedge
      \bigl(2\chi\,d\chi-(r+1)\chi^2\alpha\bigr)\wedge T .
\end{equation}
For fixed $t$ the translated functions are smooth before
restriction to $M$. One may smooth $h$ in Stokes' formula
since its mollified Hessians are locally uniformly bounded
and converge in each finite $L^p_{\loc}$. By \eqref{energy} and
Cauchy--Schwarz,
\[
 E_t:=\int\chi^2\mu |D_{\mathcal N} A_t|^2\,d\nu
      \le C_\chi E_t^{1/2}.
\]

Since $\mu$ is locally bounded, $du_t\wedge T$ is bounded in
$L^2_{\loc}$. Its distributional limit is zero by
\[
 du_t\wedge T=d\big((u_t-1)T\big)-(u_t-1)dT .
\]
Thus $du_t\wedge T$ converges weakly to zero in $L^2_{\loc}$.
The same holds for $d^c u_t\wedge T$. Indeed, on each remaining
null line, for any one-form $\phi$,
\[
 d^c u_t\wedge\phi\wedge T
     =\tfrac12 du_t\wedge(\phi\circ J_M)\wedge T ,
\]
and $J_M$ is bounded. Testing against the fixed one-form in
\eqref{stokes} now gives $E_t\to0$.

\Needspace*{7\baselineskip}
On the finite-dimensional Bers space the kernels of successive
Laurent truncations decrease to zero. Hence a finite jet
determines the Schwarzian linearly. The jet is polynomial in
finitely many bounded $b_j$ by \eqref{develop}, all included
in $A_t$ for small $t$. Thus \eqref{energy} and $E_t\to0$ give
\[
 |D_{\mathcal N} f_t|\le C_X |D_{\mathcal N} A_t|,\qquad
 df_t\wedge T\longrightarrow0\quad\text{in }L^1_{\loc}.
\]
Bounded convergence in $d(f_t T)=df_t\wedge T+f_t\,dT$ now
proves \eqref{exacttrace}. The convergence rate may depend on $X$.
\end{proof}

\subsection*{Scaling at a point of maximal rank}

We choose the center before changing coordinates. For $q$ in
the original chart write $\theta_q=dx+\ell_q(dz)$ and let
\[
 Q_s(q)=\{|\Delta z|<s,\quad
                |\Delta x+\ell_q(\Delta z)|<s^2\}.
\]
Here the increments are measured from $q$. At almost every $q$,
as $s\downarrow0$,
\begin{equation}\label{boxlimit}
 \frac1{|Q_s(q)|}\int_{Q_s(q)}|D^2h-D^2h(q)|\longrightarrow0 .
\end{equation}
In fact, $\ell_q$ is Lipschitz in $q$. If two boxes of radii
$s'\le s$ intersect, their centers are $O(s)$ apart.
Replacing one slope by the other changes the last coordinate
by $O(s)\,O(s)=O(s^2)$. Thus the smaller box lies in $Q_{Cs}$
about the center of the larger one.

Let $K$ be a compact subset of the set where the maximal
box average of $|g|$ exceeds $\lambda>0$. From a finite cover of
$K$ by boxes of average greater than $\lambda$, select disjoint
boxes $Q_j$ in decreasing order of radius, discarding those
meeting a selected box. Their fixed enlargements cover $K$.
As $|Q_s(q)|=c_n s^{2n}$,
\[
              |K|\le C\sum_j |Q_j|\le C\|g\|_1/\lambda .
\]
Approximation by continuous functions gives \eqref{boxlimit}.

Choose a rank $r$ point satisfying \eqref{boxlimit} where $Dh$
is differentiable. Such points exist by the definition of $r$.
Center the chart there, flatten the tangent plane as in
\eqref{halfspace} and use \eqref{convexchange} with $\tau=0$.
In the new coordinates
\begin{equation}\label{flatjet}
 h(z,x)=Q(z,\bar z)+o(|z|^2+x^2),\qquad Q\ge0,\quad \rank Q=r .
\end{equation}
The change induces a $C^{1,1}$ local diffeomorphism of the graph
parameters. At the center the differential of the new real
coordinate is a nonzero multiple of $\theta_q$, since both
annihilate the complex tangent.
Thus the inverse image of $\{|z|<s,\ |x|<s^2\}$ lies in $Q_{Cs}(q)$
by Taylor's formula. The volume ratios are bounded. The chain rule expresses
the new Hessian as a linear function of the old Hessian with
continuous coefficients, plus a continuous term.
Hence \eqref{boxlimit} persists in the new coordinates.

Put
\[
 S_\eps(z,w)=(\eps z,\eps^2w),\qquad
 H(z,x)=\eps^{-2}h(\eps z,\eps^2x).
\]
We now use $\theta,\alpha,T$ for the forms on the graph of $H$
and $\theta_0,T_0$ for the corresponding forms of $Q$.

\begin{lemma}\label{scale}
On fixed compact boxes, as $\eps\downarrow0$,
\begin{equation}\label{rates}
 \begin{aligned}
 H&\to Q\ \text{in }C^1,\qquad T\to T_0\ \text{in }L^1,\\
 \|H_x\|_\infty+\|\alpha\|_1+\|dT\|_1&=o(\eps).
 \end{aligned}
\end{equation}
For fixed $A$, almost everywhere on $|z|\le A$, $|x|\le2/\eps$,
\begin{equation}\label{stripbounds}
 |DH|+|D^2H|+|T|\le C,\qquad
 |H_x|+|\alpha|+|dT|\le C\eps,\qquad |H_{xx}|\le C\eps^2 .
\end{equation}
\end{lemma}
\begin{proof}
All $z$ derivatives here are real. Differentiability of $Dh$
and \eqref{flatjet} give $C^1$ convergence and $H_x=o(\eps)$
uniformly on fixed boxes. The mixed part of the quadratic
expansion vanishes, so \eqref{boxlimit} gives
\begin{equation}\label{mixedlimit}
 D_z^2 H\to D_z^2 Q\ \text{in }L^1,\qquad
             \|D_z H_x\|_1=o(\eps).
\end{equation}
Indeed $D_z H_x(z,x)=\eps(D_z h_x)(\eps z,\eps^2x)$.
On the larger strip, $Dh(0)=0$ and the Lipschitz bound for $Dh$
give $|D_zH|\le C$, $|H_x|\le C\eps$ and
\[
 |D_z^2H|+\eps^{-1}|D_zH_x|+\eps^{-2}|H_{xx}|\le C .
\]
The formula for $\theta$ now gives $d\theta\to d\theta_0$
in $L^1_{\loc}$ with a uniform bound, and
$|\alpha|\le C(|D_z H_x|+|H_{xx}|)$.
Equations \eqref{formT} and \eqref{formdT} give the stated
estimates for $T$ and $dT$.
\end{proof}

\subsection*{An interior derivative estimate}

Let $\Gamma$ denote the inverse of the coordinate change in
\eqref{flatjet}, mapping the new chart into the original
ambient space. Write $\Gamma_\eps=\Gamma\circ S_\eps$.
For any component $f$ of $B_X\circ G\circ\Gamma_\eps$ set
\[
 j_v(z,x)=(z,x+\ii H(z,x)+\ii v),\qquad f_v=f\circ j_v
                         \quad(v>0).
\]
At each fixed $\eps$ the map $G\circ\Gamma_\eps$ leaves compact
sets along the scaled graph. Thus Lemma~\ref{traceidentity}
applies in the scaled chart for each choice of $X$.

\begin{lemma}\label{transfer}
Let $\varphi=\varphi_\eps(z,x,v)$ be a one-form in $(z,x)$
supported in a fixed compact box in $v>0$. Assume uniform bounds
on its coefficients and their weak derivatives in $(z,x)$ through
order two. Then, uniformly in $X$ and in tests with these bounds,
\begin{equation}\label{transferbound}
               \int_{v>0}df_v\wedge T\wedge\varphi\,dv=o(\eps).
\end{equation}
Here $d$ acts at fixed $v$ and we integrate over $(z,x,v)$.
\end{lemma}
\begin{proof}
It suffices to prove the estimate for smooth tests. Mollification
preserves the bounds on a slightly larger compact box, and at
fixed $\eps$ we can pass to the limit by dominated convergence.

\smallskip
\noindent\emph{Derivative bounds.}
Holomorphy in $w$ gives
\[
 \mathcal P f_v=e\,\partial_x f_v,\qquad
 \mathcal P=\partial_v-\ii\partial_x,\qquad
 e=\frac{\ii}{1+\ii H_x}-\ii .
\]
On $|z|\le A$, $|x|\le1/\eps$, $0<v\le1/\eps$, we have
\begin{equation}\label{errorcoeff}
 |e|+|de|\le C\eps,\qquad |\partial_xe|\le C\eps^2,\qquad
               |df_v\wedge\theta|\le C(1+v^{-1/2}).
\end{equation}
For the last inequality take the complex tangent at $j_0(z,x)$
and translate it to $j_v(z,x)$. In every unit direction of that
plane a disc of radius $c\min\{1,\sqrt v\}$ lies inside, since
the linear term cancels and the Hessian is bounded.
The larger strip in \eqref{stripbounds}, with $A$ increased
by one, contains their projections. Cauchy's estimate applies since $|f|\le1$.
Wedging with $\theta$ removes the complementary derivative.

\smallskip
\noindent\emph{The test equation.}
Put $\zeta=x+\ii v$ and $\omega=(1+|x|+v)^{-6}$. Since
$\mathcal P=-2\ii\partial_{\bar\zeta}$, solve
$\mathcal P\Psi=\varphi$ componentwise by the Cauchy kernel.
More precisely, extend the data by zero, apply the fundamental
solution to $(\zeta+\ii)^6\varphi$, then divide by $(\zeta+\ii)^6$
on $v\ge0$. This preserves support in $z$ and gives
\[
 |\Psi|+|d\Psi|+|\partial_x d\Psi|\le C\omega .
\]
Translation puts the graph derivatives on the data in the
convolution. Local integrability of the Cauchy kernel gives the
bound on compact sets, and the denominator gives decay at infinity.

Cut off $\Psi$ in $|x|,v<1/\eps$ with a smooth cutoff equal to
one for $|x|+v<1/(2\eps)$ and derivatives of order $j$ bounded
by $C_j\eps^j$. The resulting form $\Phi$ satisfies the bounds
for $\Psi$ and
\[
 \mathcal P\Phi=\varphi+E,\qquad |E|+|dE|\le C\eps \omega
            \mathbf 1_{\{|x|+v\ge1/(2\eps)\}} .
\]

\smallskip
\noindent\emph{The boundary term.}
By \eqref{rates} the contribution of $f_v\,dT$ in
$d(f_vT)$ is $o(\eps)$. Replacing $\varphi$ by $\mathcal P\Phi$
in the pairing with $d(f_vT)$ and moving $d$ to $E$ gives an
error bounded by
\[
 \int |T|\,|dE|\,dV(z)\,dx\,dv=o(\eps).
\]

The form $T$ has odd degree $2n-3$ and $d\mathcal P=\mathcal P d$.
For $\delta>0$, integration by parts first in
the graph variables and then in $v,x$ yields
\begin{equation}\label{volumeidentity}
 \begin{aligned}
 \int_{v>\delta}d(f_vT)\wedge\mathcal P\Phi\,dv
  &=-\int f_\delta T\wedge d\Phi(\cdot,\delta)\\
  &\quad-\int_{v>\delta}\mathcal P(f_vT)\wedge d\Phi\,dv .
 \end{aligned}
\end{equation}
At fixed $\eps$, \eqref{exacttrace} gives
\[
 \lim_{\delta\downarrow0}\int f_\delta T\wedge d\Phi(\cdot,\delta)
     =\int f^*dT\wedge\Phi(\cdot,0).
\]
This last integral is $o(\eps)$ by \eqref{rates} on fixed boxes
and \eqref{stripbounds} with the weight $\omega$ on the tails.

\smallskip
\noindent\emph{The volume term.}
We use the two identities
\begin{align}
 \mathcal P(f_v T)
 &=\partial_x(e f_v T)-(\partial_x e)f_v T
                         -(\ii+e) f_v\,\partial_x T,\label{commute}\\
 \partial_x T
 &=(r+1)\alpha\wedge(d\theta)^r\wedge\beta^{k-1}
          -r\,d\bigl(\theta\wedge\alpha\wedge(d\theta)^{r-1}
                                 \wedge\beta^{k-1}\bigr).\label{diffT}
\end{align}
Omit the last term when $r=0$. Equation \eqref{diffT} follows
by differentiating \eqref{formT} and using
$\partial_x d\theta=d\alpha$.

Move the first $\partial_x$ in \eqref{commute} onto $d\Phi$.
For the exact term in \eqref{diffT}, move $d$ onto
$(\ii+e)f_v$, since $d^2\Phi=0$. The derivative of $f_v$ then
occurs only in $df_v\wedge\theta$.

For Lipschitz coefficients, perform these operations first with
$\theta,e$ mollified at fixed $\eps,\delta$. Replacing $e$ by its mollification in
$\mathcal P f_v=e\,\partial_x f_v$ produces a vanishing error,
since $\partial_x f_v$ is bounded on the truncated box. After integration
by parts only first derivatives of the coefficients remain.
They converge in every finite $L^p$ with uniform bounds.

Up to uniform factors, the resulting integrands are bounded by
\[
 |e|\,|\partial_x d\Phi|,\qquad |\partial_x e|\,|d\Phi|,\qquad
 |\alpha|\bigl(1+|de|+|df_v\wedge\theta|\bigr)|d\Phi| .
\]
By \eqref{errorcoeff} the volume term is bounded by
\[
 C\int_{v>\delta}\omega
   \bigl(|e|+\eps^2+|\alpha|(1+v^{-1/2})\bigr)\,dV(z)\,dx\,dv .
\]
Let $\delta\downarrow0$ first. On fixed boxes,
$|e|\le |H_x|=o(\eps)$ and $\|\alpha\|_1=o(\eps)$ by
\eqref{rates}. Thus the integral on each fixed box divided by
$\eps$ tends to zero, since $v^{-1/2}$ is integrable at zero.
On the full strip the integrand divided by $\eps$ is bounded by
$C\omega(1+v^{-1/2})$ by \eqref{stripbounds} and \eqref{errorcoeff}.
The bound is integrable on the fixed $z$ support and independent
of $X$. Combining the two terms of \eqref{volumeidentity}
proves \eqref{transferbound}.
\end{proof}

\subsection*{Recovery of the coordinates}

\begin{proposition}\label{fullrank}
On a $C^{1,1}$ boundary graph of a bounded realization of
$\T_{g,m}$, $n\ge2$, the Levi form is positive definite on a
set of positive measure in every nonempty open part.
\end{proposition}
\begin{proof}
Otherwise restrict to an open part where the essential maximum
rank is $r\le n-2$. Use the chart of Lemma~\ref{scale} and set
\[
 X_\eps=G(\Gamma_\eps(0,\ii)),\qquad
 F_\eps=B_{X_\eps}\circ G\circ\Gamma_\eps .
\]
Since $H\to Q$ locally uniformly and $Q(0)=0$, a fixed ball
about $(0,\ii)$ lies on the inner side. Since $F_\eps(0,\ii)=0$, Schwarz's lemma
gives $|F_\eps|<r_0/2$ on a smaller fixed ball. By \eqref{squeeze},
\begin{equation}\label{recovery}
 \Gamma_\eps=U_\eps\circ F_\eps,\qquad
 U_\eps=G^{-1}\circ B_{X_\eps}^{-1}\colon r_0\B^n\to D .
\end{equation}
As $D$ is bounded, Cauchy's estimates give uniform bounds
through order two for the matrix
$J_\eps=(DU_\eps)\circ F_\eps$ on a still smaller ball.

Choose a smooth graph one-form $\psi$ supported so close to
$(z,x,v)=(0,0,1)$ that $j_v$ maps the support into this ball.
By \eqref{stripbounds}, each entry of $(J_\eps\circ j_v)\psi$
satisfies the test bounds of Lemma~\ref{transfer}. The chain
rule in \eqref{recovery} gives
\[
 d(\Gamma_\eps\circ j_v)
     =(J_\eps\circ j_v)\,d(F_\eps\circ j_v).
\]
Applying \eqref{transferbound} componentwise and summing yields
\[
 \int_{v>0}d(\Gamma_\eps\circ j_v)\wedge T\wedge\psi\,dv=o(\eps).
\]
The last coordinate of $S_\eps$ has scale $\eps^2$, so
$\eps^{-1}d(\Gamma_\eps\circ j_v)$ converges uniformly on the
support to $D\Gamma(0)(dz,0)$. Divide by $\eps$ and use
$T\to T_0$ in $L^1_{\loc}$. Invertibility of $D\Gamma(0)$ gives
\[
 \int_{v>0} dz_j\wedge T_0\wedge\psi\,dv=0
                         \qquad (1\le j\le n-1).
\]
Diagonalize $Q$ and choose a null coordinate $z_j$.
The $r$ positive directions occur in $(d\theta_0)^r$ and the
other $k-1$ null directions in $\beta^{k-1}$.
Thus $dz_j\wedge T_0\wedge d\bar z_j$ is a nonzero constant
volume form. Taking $\psi=\chi\,d\bar z_j$ with a nonnegative
bump $\chi$ of positive integral gives a contradiction.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{main}]
For $\X=\T_{g,m}$, $n\ge2$, the complete geodesic metric $d_\T$
is proper by Hopf--Rinow. The automorphism group is discrete by
Royden~\cite{Roy} and Earle and Kra~\cite{EK}
(see \cite[remark after Theorem~1]{KLW}). Lemma~\ref{descent}
with $Z=\mathcal M_{g,m}$ gives \textup{(iii)}.

If $\partial D$ had a $C^{1,1}$ patch,
Proposition~\ref{fullrank} would give a point of second order
Taylor expansion with positive definite Levi form.
Corollary~\ref{mpchart} excludes such a point.

If $n=2$, rotate a $C^1$ patch to make its tangent plane
horizontal at the origin. Then $\Lip_x h<c_{\X}$ near zero,
contrary to Proposition~\ref{low}.
\end{proof}

\section{Transverse sections of a degenerate boundary}\label{sec:geometry}

On a smooth hypersurface of constant Levi rank the Levi kernel
is tangent to a complex foliation~\cite[Theorem~6.1]{Freeman},
\cite[Theorem~3.1]{Fu}. To apply Proposition~\ref{compare} at
$C^2$ regularity we need bi-Lipschitz maps between sections.
We first make the sections strongly convex.

\subsection*{Convexifying one section}

In \eqref{graph} write $z=(\zeta,u)\in\Cplx\times\Cplx^\ell$ and set
\begin{equation}\label{rho}
 Y=(u,w),\qquad s=(u,x),\qquad
 \rho(\zeta,Y)=h(\zeta,s)-y,\qquad \Omega=\{\rho<0\}.
\end{equation}
A section is given by fixing $\zeta$. We allow $\ell=0$.
On a $C^k$ patch, $k\ge1$, the Lipschitz bound rules out vertical
tangents, so $h$ is $C^k$ by the inverse function theorem.
The same argument applies to $C^{1,1}$ patches.

\begin{lemma}\label{coordinates}
Suppose a section is $C^2$ near $p$ and, when $\ell>0$,
strongly pseudoconvex at $p$. A change of coordinates
\begin{equation}\label{triangular}
        \zeta'=\zeta,\qquad u'=u,\qquad w'=P(u,w),\qquad \deg P\le2
\end{equation}
preserves the local Lipschitz graph and makes $D_s^2h$ positive
definite at $p$ in the new coordinates. Both properties persist
for nearby polynomials $P$. The assertion also holds without $\zeta$.
\end{lemma}
\begin{proof}
Center the section at $p$. Apply \eqref{tangent}--\eqref{halfspace}
with $z=u$. In the coordinate $W=w/\omega-L(u)$ the tangent
plane is horizontal. Use \eqref{convexchange} with $\tau=1$
and set $w'=\omega\widehat W$. By \eqref{normaljet} the quadratic
part in $\Im\widehat W$ is $\mathcal L(u,\bar u)+(\Re\widehat W)^2$,
positive definite also when $\ell=0$.

The factor $\omega=1+\ii b$ preserves positivity since
\[
 \Im w'-b\Re w'=(1+b^2)\Im\widehat W,\qquad
 \Re w'=\Re\widehat W+O\bigl(|u|^2+(\Re\widehat W)^2\bigr).
\]
The polynomial $P$ in \eqref{triangular} has $P_w(0)=1$.
On a smaller chart the inverse $w=\psi(u,w')$ satisfies
\begin{equation}\label{inversebound}
                  (1+\Lip h)|\psi_{w'}-1|<1/2 .
\end{equation}
Increasing $\Im w'$ by $\delta>0$ decreases
$\rho(\zeta,u,\psi(u,w'))$ by at least $\delta/2$. Thus the
full graph stays Lipschitz. The strict bound \eqref{inversebound}
and positivity of the section Hessian persist under small
changes of the coefficients.
\end{proof}

\subsection*{A slice with one null direction}

\begin{lemma}\label{nogap}
If a $C^2$ graph has a nonzero Levi-null vector at every point,
the maximum principle \eqref{mp} holds.
\end{lemma}
\begin{proof}
A strict reverse inequality persists for
$H_\eps=H+\eps|(\zeta,Y)|^2$ with $\eps>0$ small.
Strict plurisubharmonicity puts the maximum on the graph inside $Q$.

There $dH_\eps=a\,d\rho$ with $a\ge0$, and the Hessian of
$H_\eps-a\rho$ is nonpositive on the tangent space.
Taking the trace on the real plane spanned by a Levi-null
vector $v\ne0$ and $\ii v$, we obtain
\[
 0\ge\mathcal L_{H_\eps-a\rho}(v)
    =\eps |v|^2-a\mathcal L_\rho(v)=\eps |v|^2>0 ,
\]
where $\mathcal L$ denotes the complex Hessian.
\end{proof}

\begin{proposition}\label{plane}
Let $M$ be a $C^2$ boundary patch of a pseudoconvex domain in
$\Cplx^d$, $d\ge2$, with no strongly pseudoconvex points.
Every nonempty open piece of $M$ admits a transverse complex
slice with coordinates as in \eqref{rho} on which \eqref{mp}
holds and $D_s^2h\ge\kappa I$ for some $\kappa>0$.
\end{proposition}
\begin{proof}
Choose $p$ of maximal Levi rank $r$ in the given piece.
The Levi form $\mathcal L_M$ is semipositive and $r\le d-2$. Take
\begin{equation}\label{slice}
 \Sigma=p+(E\oplus\Cplx v\oplus\Cplx\nu),\quad
 \dim_\Cplx E=r,\quad \mathcal L_M(p)|_E>0,\quad
 0\ne v\in\ker\mathcal L_M(p),
\end{equation}
where $E\subset T_p^{1,0}M$ and $\nu$ is a complex normal.
Near $p$ in $M\cap\Sigma$, continuity and restriction give
\begin{equation}\label{rankrestriction}
 r\le\rank\mathcal L_{M\cap\Sigma}\le\rank\mathcal L_M\le r .
\end{equation}
The complex tangent space of $M\cap\Sigma$ has dimension $r+1$.
Thus the Levi kernel has dimension one and Lemma~\ref{nogap}
gives \eqref{mp}.

Take $\zeta$ along $v$ and $Y$ along $E\oplus\Cplx\nu$.
At $\zeta=0$ the section has positive Levi form if $r>0$.
Lemma~\ref{coordinates} gives $D_s^2h(p)>0$ even for $r=0$.
The Levi rank is unchanged. Shrink the chart to obtain the
uniform bound.
\end{proof}

\subsection*{A nonconvexifiable hypersurface}

Proposition~\ref{plane} makes the transverse sections strongly
convex. The following example shows why the same change of
coordinates cannot in general make the full boundary convex.

Liu, Pu and Wang~\cite[\S\S4.4--5]{LPW} use affine pieces of a
convex boundary. We use the following observation.
On a convex $C^2$ boundary patch of Levi rank one in $\Cplx^3$,
every nonconstant holomorphic curve lies locally in a complex
affine line. Take a small piece of the curve in a ball meeting
the boundary only in the patch. A supporting real linear functional
at a point of the curve is constant along the curve by the maximum
principle. The convex hull of the small piece thus stays in the patch.

The real affine span is complex affine, since any complex linear
form with constant real part on the curve is constant there by
the open mapping theorem. If the span had complex dimension at
least two, the relative interior of the hull would contain a
complex surface, forcing Levi rank zero.

Near the origin in $\Cplx^3$ consider the graph $M_0=\{\Im w=H(z,u)\}$,
where, for small $c>0$,
\begin{equation}\label{exF}
 \begin{aligned}
 F(z,\xi)&=\tfrac12 z\xi^2+z^2\xi^7,\\
 H(z,u)&=\max_{|\xi|\le c}
       \{2\Re(u\xi-F(z,\xi))-|\xi|^2\}.
 \end{aligned}
\end{equation}

The maximand is strictly concave in the real coordinates of $\xi$.
Its unique interior maximizer satisfies $u=\bar\xi+F_\xi(z,\xi)$
and depends real analytically on $(z,u)$. Substitution gives
holomorphic curves filling $M_0$,
\begin{equation}\label{leaves}
 \gamma(z)=\bigl(z,\bar\xi+F_\xi(z,\xi),
     s+\ii|\xi|^2+2\ii(\xi F_\xi(z,\xi)-F(z,\xi))\bigr),
                        \quad s\in\R .
\end{equation}
The function $H$ is plurisubharmonic as a continuous supremum
of pluriharmonic functions. Thus the side $\Im w>H$ is pseudoconvex.
The curves give a null direction, whereas $H_{u\bar u}>0$ near
zero since $H(0,u)=|u|^2$. Hence $M_0$ is real analytic of
constant Levi rank one.

The section at $z=0$ is given by $\Im w=|u|^2$.
Lemma~\ref{coordinates} makes this section strongly convex
near the origin. By continuity the same coordinates work for
all nearby sections.

\begin{proposition}\label{ex}
No local biholomorphism maps a nonempty open piece of $M_0$
into the boundary of a convex domain.
\end{proposition}
\begin{proof}
Suppose $\Psi$ makes a patch convex. Since $\Psi\circ\gamma$ lies in an affine
line, its first two derivatives are parallel.
Write $\Gamma=(d\Psi)^{-1}d^2\Psi$ with components
$\Gamma_z,\Gamma_u,\Gamma_w$. By \eqref{leaves},
\[
     v=\gamma'=(1,p,q),\qquad
     p=\xi+14z\xi^6,\qquad q=\ii\xi^2+24\ii z\xi^7 .
\]
Comparing the first two components of $\gamma''+\Gamma(v,v)$
with those of $v$ gives
\begin{equation}\label{linecondition}
              14\xi^6=p\,\Gamma_z(v,v)-\Gamma_u(v,v).
\end{equation}

Fix $z\ne0$ in the patch. Replace $\bar\xi,s$ in \eqref{leaves}
by independent complex variables $\eta,\sigma$. The identity
\eqref{linecondition} extends from the maximally totally real set
$\eta=\bar\xi$, $\sigma\in\R$. Since
\[
       u=\eta+F_\xi,\qquad
       w=\sigma+\ii\xi\eta+2\ii(\xi F_\xi-F)
\]
has Jacobian one in $(\eta,\sigma)$, we may fix $(u,w)$ and
vary $\xi$.

With $(z,u,w)$ fixed, the right hand side of \eqref{linecondition}
is a polynomial in $p,q$ of degree at most three. Since $z\ne0$,
\[
          \deg_\xi(p^a q^b)=6(a+b)+b\qquad (a+b\le3).
\]
The degrees are distinct because $0\le b\le3<6$. Comparing
with degree six in \eqref{linecondition} leaves only $1$ and
$p$. Their span cannot contain $\xi^6$, since $p$ has a
nonzero linear term.
\end{proof}

\section{Boundary discs and the distance estimate}\label{sec:con}

For convex patches covered by affine discs, Kuai, Liu, Pu and
Wang~\cite[Theorem~2]{KLPW} constructed a holomorphic family of
interior discs and applied Tanigawa's rigidity theorem
\cite[Theorem~1]{Tan}, \cite[Theorem~2.2]{Ant}.
We construct discs in the boundary for which evaluation on
nearby sections is bi-Lipschitz. Proposition~\ref{compare}
then gives the distance estimate.

\subsection*{The section variables}

In \eqref{rho} assume that $\Omega$ is locally pseudoconvex
and that the sections are $C^1$ with
\begin{equation}\label{uc}
 \begin{aligned}
 |D_s h(\zeta,s)-D_s h(\zeta,s')|&\le K|s-s'|,\\
 \langle D_s h(\zeta,s)-D_s h(\zeta,s'),s-s'\rangle
       &\ge\kappa|s-s'|^2 ,
 \end{aligned}
\end{equation}
where $0<\kappa\le K$ are independent of $\zeta$ and the brackets
denote the real Euclidean inner product.
Proposition~\ref{plane} gives these bounds on a $C^2$ slice.
The weaker hypotheses in \eqref{uc} will be used in
Section~\ref{sec:sections}.

\begin{lemma}\label{grad}
On smaller products $D_sh$ is uniformly $1/2$-H\"older in $\zeta$.
After a complex linear change of $Y$ at a point centered at zero
we may assume $D_sh(0,0)=0$, preserving \eqref{uc} with new constants.
\end{lemma}
\begin{proof}
For each unit direction in $s$, a difference quotient of
step $t$ approximates the directional derivative within $Kt/2$.
The Lipschitz bound for $h$ therefore gives
\begin{equation}\label{holdergrad}
 |D_sh(\zeta,s)-D_sh(\zeta',s)|
           \le Kt+2(\Lip h)|\zeta-\zeta'|/t .
\end{equation}
Taking $t=|\zeta-\zeta'|^{1/2}$ for nearby parameters proves
the H\"older estimate on smaller products.

Use $w'=w/(1+\ii b)-L(u)$ from \eqref{halfspace} at the center.
On the graph $x'=\Re w'$ satisfies
$\partial_x x'=(1+bh_x)/(1+b^2)$, close to one. The projection
is uniformly bi-Lipschitz and the side is preserved since
$\partial_{y'}\rho=-(1+bh_x)<0$. On each section put
\begin{equation}\label{quad}
 E_h(s,t)=h(t)-h(s)-D_sh(s)(t-s),\qquad
 \frac\kappa2|t-s|^2\le E_h(s,t)\le\frac K2|t-s|^2 .
\end{equation}
For the new graph $\widetilde h$ and corresponding points $s',t'$,
the chain rule gives
\begin{equation}\label{newquad}
          E_{\widetilde h}(s',t')=\frac{E_h(s,t)}{1+b h_x(s)} .
\end{equation}
Adding the two lower bounds with the points interchanged gives
the second inequality in \eqref{uc}. The gradient bound follows from the
chain rule and the inverse Lipschitz bound.
\end{proof}

\subsection*{The conormal lift}

Let $h_u$ denote the row of complex derivatives. The outward
conormals to the section at $\zeta$ form the set
\begin{equation}\label{lift}
 \Lambda_\zeta=\{(Y,P):\rho(\zeta,Y)=0,\quad
 P=(p,v)=2\lambda\partial_Y\rho
      =(2\lambda h_u,\lambda(h_x+\ii)),\quad\lambda>0\}.
\end{equation}
Here $PY=\sum_j p_j u_j+v w$. Use Lemma~\ref{grad} to arrange
$D_sh(0,0)=0$ and work near $Y=0$, $P=(0,\ii)$. Introduce the
complex linear coordinates
\begin{equation}\label{linear}
 Z=X+\ii B=(u+p,-\ii(u-p),2w/\delta,-\ii\delta v)
                             \in\Cplx^{2\ell+2},\qquad\delta>0 .
\end{equation}
Identify the first two real blocks with one complex vector.
Since
\[
 \Re(u+p)+\ii\Im(u-p)=u+\bar p,\qquad
      \bar p=\lambda g,\qquad g=2\overline{h_u},
\]
the real and imaginary blocks in \eqref{linear} are
\begin{equation}\label{blocks}
 \begin{aligned}
 X&=(u+\lambda g,\,2x/\delta,\,\delta\lambda),\\
 B&=(-\ii(u-\lambda g),\,2h/\delta,\,-\delta\lambda h_x).
 \end{aligned}
\end{equation}

\begin{lemma}\label{liftgraph}
For small fixed $\delta$, $\Lambda_\zeta$ is a graph $B=H(\zeta,X)$
satisfying \eqref{holder} on a common product. The coordinates
$(s,\lambda)$ and $X$ are uniformly bi-Lipschitz on each section.
\end{lemma}
\begin{proof}
Write $\Delta$ for a difference at fixed $\zeta$ and
$A=\lambda D_s h$. Discarding the square
$(2\delta^{-1}\Delta x-\delta\Delta(\lambda h_x))^2$ gives
\begin{equation}\label{difference}
 \begin{aligned}
 |\Delta X|^2-|\Delta B|^2
 &\ge 4\langle\Delta s,\Delta A\rangle+\delta^2|\Delta\lambda|^2\\
 &\quad-2\delta^2|\Delta(\lambda h_x)|^2-4\delta^{-2}|\Delta h|^2 .
 \end{aligned}
\end{equation}
For $1/2<\lambda<2$ and $|D_sh|\le\eta$, \eqref{uc} gives
\begin{equation}\label{mixed}
 \begin{aligned}
 \langle\Delta s,\Delta A\rangle
   &\ge(\kappa/2)|\Delta s|^2-\eta|\Delta s|\,|\Delta\lambda|,\\
 |\Delta A|&\le 2K|\Delta s|+\eta|\Delta\lambda|,\qquad
 |\Delta h|\le\eta|\Delta s|.
 \end{aligned}
\end{equation}
Choose $\delta$ so that $8\delta^2 K^2<\kappa$. At $\eta=0$ the coefficients
of $|\Delta s|^2$ and $|\Delta\lambda|^2$ in the lower bound
are $2\kappa-8\delta^2K^2$ and $\delta^2$. Shrinking the chart
makes $\eta$ small, so for some $c_0,C_0>0$,
\begin{equation}\label{coercive}
 c_0|\Delta(s,\lambda)|^2\le|\Delta X|^2-|\Delta B|^2,\qquad
 |\Delta X|\le C_0|\Delta(s,\lambda)|.
\end{equation}
Invariance of domain for $(\zeta,s,\lambda)\mapsto(\zeta,X)$
gives the common product. By \eqref{coercive},
$\Lip_X H\le(1-c_0/C_0^2)^{1/2}<1$.

At fixed $(s,\lambda)$ both $X$ and $B$ are $1/2$-H\"older in
$\zeta$ by Lemma~\ref{grad}. At fixed $X$, the inverse bound in
\eqref{coercive} gives the same estimate for $(s,\lambda)$.
Substitution in \eqref{blocks} proves \eqref{holder}.
\end{proof}

\subsection*{From attached discs to boundary discs}

Apply Lemma~\ref{bishop} to the graph of Lemma~\ref{liftgraph}.
Inverting \eqref{linear} gives holomorphic discs $(Y_a,P_a)$
close to the reference lift with
\begin{equation}\label{circle}
              (Y_a(\xi),P_a(\xi))\in\Lambda_{r\xi}
                               \qquad (|\xi|=1).
\end{equation}

\begin{lemma}\label{support}
Under \eqref{mp}, the inclusion \eqref{circle} holds throughout
$\overline\D$.
\end{lemma}
\begin{proof}
Suppress $a$. By Lemma~\ref{inside}, $\rho(r\xi,Y(\xi))\le0$.
Fix a small closed ball $C$ about zero. Take the discs so
close to the reference lift that $Y(\overline\D)\subset\operatorname{int}C$.
For $Y'=(u',w')\in C$ put
\[
       \Phi(\xi,Y')=\Re\bigl(P(\xi)(Y'-Y(\xi))\bigr).
\]
On $|\xi|=1$ and $\rho(r\xi,Y')\le0$, the supporting plane
inequality for the convex section gives $\Phi\le0$.

At the reference lift $\Phi=-\Im w'$, which is strictly negative
on $\partial C\cap\{\rho(0,Y')\le0\}$ by \eqref{quad}.
By compactness, for discs close enough to this lift,
\begin{equation}\label{side}
 \Phi(\xi,Y')<0\quad\text{if }|\xi|\le1,\quad Y'\in\partial C,
                         \quad\rho(r\xi,Y')\le0 .
\end{equation}
Fix $(\xi_0,Y'_0)$ with $|\xi_0|<1$, $Y'_0\in\operatorname{int}C$
and $\rho(r\xi_0,Y'_0)<0$. For $|\xi_0|<t<1$ apply \eqref{mp}
to $\Phi(\zeta/r,Y')$, pluriharmonic near the closure of
$rt\D\times\operatorname{int}C$.

By \eqref{side} only the cap $|\xi|=t$, $Y'\in C$, $\rho\le0$
remains. As $t\uparrow1$, every limit point of maximizers on
these caps satisfies $|\xi|=1$ and $\rho\le0$, so $\Phi\le0$ there
by \eqref{circle} and convexity of the section. Compactness gives
$\Phi(\xi_0,Y'_0)\le0$, and continuity extends the bound to the graph.

Since $P$ stays close to $(0,\ii)$, it never vanishes.
The equality $\Phi(\xi,Y(\xi))=0$ excludes an interior point,
since a nonconstant real linear functional has no interior maximum.
Thus $Y(\xi)$ lies on the graph, and $P(\xi)$ is an outward
conormal there.
\end{proof}

\begin{proposition}\label{uniform}
Suppose \eqref{mp} and \eqref{uc} hold in the locally pseudoconvex
graph \eqref{rho}. There is an open piece $S$ of the section at
$\zeta=0$ such that, for each sufficiently small $\zeta_1\ne0$,
$S$ is bi-Lipschitz equivalent to an open piece of the section
at $\zeta_1$ by a map pairing points on a common boundary disc.
\end{proposition}
\begin{proof}
Fix $r$ in \eqref{circle}. Lemma~\ref{support} and $\Re Z_a(0)=a$
show that the centers parametrize an open part of $\Lambda_0$.
For $|\xi|\le1/2$ with $C_1|\xi|<1/2$, \eqref{parameter} gives
\[
 \tfrac12|a-a'|\le|\Re Z_a(\xi)-\Re Z_{a'}(\xi)|
                    \le\tfrac32|a-a'| .
\]
Thus evaluation is bi-Lipschitz also in $(s,\lambda)$ by
Lemma~\ref{liftgraph}.

Take neighborhoods $U_0\Subset U_1$ of $(0,1)$ in $(s,\lambda)$.
By \eqref{parameter}, scaling $P$ by a positive factor near one
sends centers in $U_0$ into $U_1$ and keeps the discs in the
chart. This preserves \eqref{circle}, so uniqueness in
Lemma~\ref{bishop} gives
\begin{equation}\label{homogeneous}
          (s,\lambda)\longmapsto
                 \bigl(\tau_\xi(s),\lambda\,b_\xi(s)\bigr).
\end{equation}
At $\lambda=1$ both components are Lipschitz. By \eqref{blocks},
$\delta(b_\xi(s)-1)$ is the last component of
$\Re Z_a(\xi)-a$. Thus \eqref{parameter} and Cauchy's estimate
give $b_\xi(s)=1+O(|\xi|)$ uniformly on a smaller ball.

For small $|\xi|$, the ratio $\lambda'=b_\xi(s)/b_\xi(s')$
is admissible for all $s,s'$ there.
The images of $(s,1)$ and $(s',\lambda')$ under
\eqref{homogeneous} have equal last components.
The inverse bound gives
\[
                   |s-s'|\le C|\tau_\xi(s)-\tau_\xi(s')|.
\]
Invariance of domain makes the image open. Taking $\xi=\zeta_1/r$
gives the required map.
\end{proof}

\subsection*{The distance estimate}

\begin{theorem}\label{metric}
Let $\Omega\subset\Cplx^d$ be pseudoconvex, $d\ge2$, and let
$M\subset\partial\Omega$ be a $C^2$ patch without strongly
pseudoconvex points. Suppose $G\colon\Omega\to\T_{g,m}$ is
holomorphic and leaves compact sets along $M$.

For every integer $b\ge2$, each nonempty open piece of $M$
contains distinct points $p^1,\ldots,p^b$ with smooth inward
transverse arcs $p^\nu_t$, $p^\nu_0=p^\nu$, such that
\begin{equation}\label{join}
 \lim_{t\downarrow0}\max_{1\le\mu,\nu\le b}
 d_{\T}\bigl(G(p^\mu_t),G(p^\nu_t)\bigr)=0 .
\end{equation}
\end{theorem}
\begin{proof}
Take the slice $\Sigma$ of Proposition~\ref{plane} in the given
piece. In a small coordinate ball $B$, $\Sigma\cap\Omega\cap B$
is relatively closed in $\Omega\cap B$, so the sum of nonnegative
plurisubharmonic exhaustions of $\Omega$ and $B$ exhausts this slice.
On a smaller product \eqref{mp} and \eqref{uc} hold, and $G$
still leaves compact sets along the graph in $M$.

Choose $b-1$ distinct small nonzero values of $\zeta$.
Proposition~\ref{uniform} pairs the corresponding sections with
a common central piece $S$. Proposition~\ref{compare} applied
to $G$ on the slice with $E=S$ gives \eqref{join}.

The rays give smooth inward arcs in the original coordinates.
They are transverse to $M$ since a defining function for $M$
restricts to one for the slice.
\end{proof}

\subsection*{Proper holomorphic maps}

A proper holomorphic map into $\T_{g,m}$ has pseudoconvex
source by the exhaustion in
Section~\ref{sec:compare}. For a map of degree $a$ we use
$a+1$ arcs and products over the fibers to allow for branching.

\begin{corollary}\label{finite}
Let $\Omega\subset\Cplx^n$ be a bounded domain, $n=3g-3+m\ge2$.
If there is a proper holomorphic map $G\colon\Omega\to\T_{g,m}$,
strongly pseudoconvex points are dense in every $C^2$ patch of
$\partial\Omega$.
\end{corollary}
\begin{proof}
The fibers are compact analytic sets in $\Cplx^n$, hence finite.
By equality of dimensions and Remmert's theorem, $G$ is onto.
Let $a$ be its degree.

If a nonempty open part of a $C^2$ patch contains no strongly
pseudoconvex point, Theorem~\ref{metric} gives $a+1$ arcs $p_t^\nu$
with distinct endpoints $p^\nu$ in that part.

Choose a linear form $L$ separating the $p^\nu$ and set
$\ell_\nu=L(p^\nu)$. Take $\delta>0$ so that the discs
$B_\delta(\ell_\nu)$ are disjoint. Over regular values $X$, put
\begin{equation}\label{products}
 H_\nu(X)=\prod_{z\in G^{-1}(X)}(L(z)-\ell_\nu),\qquad
                  \max_{1\le\nu\le a+1}|H_\nu(X)|\ge\delta^a .
\end{equation}
Indeed, one disc misses all $a$ values of $L$ on the fiber.
Each product is holomorphic by symmetry and bounded since
$\Omega$ is bounded. By the theorems of Remmert and Sard, the
critical values form a proper analytic set $A$. Each $H_\nu$
extends holomorphically across $A$ by removability, and the
lower bound in \eqref{products} persists by continuity.

On a regular fiber, one factor gives
$|H_\nu(G(z))|\le C|L(z)-\ell_\nu|$. Since $G$ is onto,
$G^{-1}(A)$ is a proper analytic subset of $\Omega$, so the
estimate extends by density. After rescaling $H_\nu$ into $\D$,
Schwarz--Pick and \eqref{join} give
\[
 |H_\nu(G(p_t^1))|
 \le C|L(p_t^\nu)-\ell_\nu|
       + C' d_\T\bigl(G(p_t^1),G(p_t^\nu)\bigr)=o(1).
\]
Thus every product $H_\nu(G(p_t^1))$ tends to zero,
contradicting \eqref{products}.
\end{proof}

\subsection*{Sections of an isometrically embedded domain}

For a proper holomorphic Kobayashi isometry, two arcs suffice in
Theorem~\ref{metric}. We only need the isometry on the full domain.

\begin{corollary}\label{dense}
Suppose a bounded domain $D$ admits a proper holomorphic
Kobayashi isometry $G\colon D\to\T_{g,m}$. Let $S$ be a
transverse complex section of dimension at least two,
possibly $D$ itself. The strongly pseudoconvex points of $S$
are dense in every $C^2$ patch of its relative boundary
lying in $\partial D$.
\end{corollary}
\begin{proof}
Restrict a plurisubharmonic exhaustion of $D$ to the section
and add one for the coordinate ball. The section is therefore
pseudoconvex. By properness, $G$ leaves compact sets along
the patch. On an open piece without strongly pseudoconvex
points, Theorem~\ref{metric} with $b=2$ would contradict
\eqref{separate} in $D$.
\end{proof}

Taking $S=D$ in Corollary~\ref{dense} and applying
Corollary~\ref{mpchart} gives a direct proof of the $C^2$ case
of Theorem~\ref{main}.

\section{Transverse sections and totally geodesic submanifolds}\label{sec:sections}

\subsection*{Generic transverse sections}

Let $D$ be a bounded realization of a complex manifold $\X$ of
dimension $n\ge2$ satisfying \textup{(i)--(iii)} of
Section~\ref{sec:proofs}. Assume that $D$ admits a proper
holomorphic Kobayashi isometry into a Teichm\"uller space.
We use the notation of \eqref{graph}.

\begin{lemma}\label{closed}
Each of the following sets of parameters is closed and nowhere
dense in $U$.
\begin{enumerate}
\setlength{\itemsep}{3pt}\setlength{\parsep}{0pt}
\renewcommand{\labelenumi}{\textup{(\alph{enumi})}}
\item For $n=2$, fix $|\theta|<\pi/2$ and
$0<\delta<\arctan c_{\X}$. Take all $\zeta$ such that
\begin{equation}\label{chord}
 |\arctan a-\theta|\le\delta,\qquad
 a=\frac{h_\zeta(x')-h_\zeta(x)}{x'-x}\quad(x<x'\text{ in }V).
\end{equation}
\item For $n\ge3$, fix $0<\kappa\le K$. Take all $\zeta$ for which
$h_\zeta$ is $C^1$ and satisfies \eqref{uc} on $V$.
\end{enumerate}
\end{lemma}
\begin{proof}
\textup{(a)} Closedness follows from continuity of each chord slope.
If the set contained a ball, rotate $w$ by $e^{-\ii\theta}$ over
that ball. For every chord, \eqref{chord} gives
\[
 \cos\theta+a\sin\theta\ge\cos\delta,\qquad
 \left|\frac{a\cos\theta-\sin\theta}{\cos\theta+a\sin\theta}\right|
       \le\tan\delta .
\]
The first bound makes the graph projection locally bi-Lipschitz.
Increasing the new vertical coordinate by $t>0$ increases $y-h$
by at least $t\cos\delta$, so the side is preserved.
The new slope is at most $\tan\delta<c_{\X}$, contrary to \eqref{slope}.

\textup{(b)} Along any convergent sequence of such parameters, the
gradients are uniformly bounded and $K$-Lipschitz. A subsequence
converges locally uniformly. Integration on line segments identifies
the limit with the gradient of the limiting section. Both bounds
in \eqref{uc} pass to the limit.

If the set contained an open ball, $h_x$ would be continuous by
Lemma~\ref{grad}. Corollary~\ref{mpchart} gives \eqref{mp} locally.
Propositions~\ref{uniform} and~\ref{compare} would then contradict
\eqref{separate}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{sections}]
We first treat generic sections for any $\X$ as in
Lemma~\ref{closed}.

For $n=2$, fix $\delta$ as in Lemma~\ref{closed}\textup{(a)}.
On a $C^1$ arc the tangent angle is continuous. By the mean
value theorem, \eqref{chord} holds on a smaller interval with
rational endpoints for some rational $\theta$. Thus the exceptional
parameters lie in a countable union of nowhere dense sets.

Let $n\ge3$. A $C^2$ patch of a section contains a strongly
pseudoconvex point by Corollary~\ref{dense}. By
Lemma~\ref{coordinates}, a change \eqref{triangular} makes the
real Hessian positive definite there and preserves the full
Lipschitz graph. We may take $P$ with coefficients in
$\mathbb Q+\ii\mathbb Q$ by openness.

For each such $P$ take a countable cover by charts on which the
transformed graph exists. In each chart use a countable basis
of products $U'\times V'$. On one such product the transformed
function $\widetilde h$ satisfies, for the chosen $\zeta$,
\begin{equation}\label{rational}
 \kappa I\le D_s^2\widetilde h_\zeta\le KI\quad\text{on }V',
 \qquad \kappa,K\in\mathbb Q,\quad 0<\kappa\le K .
\end{equation}
Integration along segments gives \eqref{uc}. Since
\eqref{triangular} fixes $\zeta$, countably many sets from
Lemma~\ref{closed}\textup{(b)} cover the exceptional parameters.
Each is nowhere dense in $U'$ and hence in $U$, since the only
additional closure points lie in $\partial_U U'$.

In either case, let $(F_j)_{j\ge1}$ be the nowhere dense sets above.
Then $E=U\setminus\bigcup_{j\ge1}F_j$ is residual, and for each
$\zeta\in E$, $h_\zeta$ is not $C^k$ on any nonempty open ball in $V$.

For $\X=\T_{g,m}$ a biholomorphism $D\to\X$ is a proper
holomorphic Kobayashi isometry. The proof of Theorem~\ref{main}
verifies \textup{(i)--(iii)}. When $n=2$, Proposition~\ref{low} gives
\eqref{absolute} with $c=\min\{c_{\T_{0,5}},c_{\T_{1,2}}\}$,
independent of the realization and the chart.
\end{proof}

\subsection*{Totally geodesic submanifolds}

\begin{proof}[Proof of Corollary~\ref{tot}]
By total geodesy the Teichm\"uller segment between any two
points of $N$ lies in $N$. Thus the intrinsic path distance
on $N$ agrees with the restriction of $d_\T$
\cite[\S1]{LP}. Completeness makes $N$ closed.

The inverse image of $N$ under the Teichm\"uller disc through
two distinct points of $N$ is a closed analytic subset of $\D$
containing a geodesic segment. Hence the entire disc lies in $N$.

If $n\ge3$, Jia~\cite[Theorem~1.1]{Jia} identifies $N$ with a
Teichm\"uller space, so Theorems~\ref{main} and~\ref{sections} apply.

For $n=2$, Liu and Pu~\cite[Theorem~1.1]{LP} show that $N$ is
biholomorphic to $\T_{0,5}$ or to one of four lifts of algebraic
surfaces. For the independent classification of the primitive
examples see Apisa and Jia~\cite[Corollary~1.6]{AJ}.
Theorems~\ref{main} and~\ref{sections} apply to $\T_{0,5}$.

In the four remaining cases take $p,q\in N$, $p\ne q$, and
a Teichm\"uller disc $\gamma$ with $\gamma(0)=p$, $\gamma(t)=q$.
Schwarz--Pick for $\D\to N\to\T_{g,m}$ gives
\[
        d_\T(p,q)\le k_N(p,q)\le k_\D(0,t)=d_\T(p,q)
\]
as in \cite[\S2.1]{LP}. Thus the inclusion is a holomorphic
Kobayashi isometry. Since $N$ is closed, the inclusion is proper.
Each closed ball in $N$ is the intersection of $N$ with a compact
ambient ball, proving \textup{(i)}.

A general point of $N$ is isolated in its automorphism
orbit~\cite[Lemma~8.9]{LP}. Its orbit under any continuous
one-parameter subgroup is connected, hence a singleton.
The subgroup fixes a dense set, proving \textup{(ii)}.

Let $\Phi\colon Y\to N$ be a biholomorphism from the corresponding
lift. For $u$ as in \textup{(iii)}, $u\circ\Phi$ is $\Aut(Y)$-invariant,
hence invariant under the stabilizer of $Y$. Lemma~\ref{descent}
implies that $u$ is constant.

As in the proof of Theorem~\ref{main}, Proposition~\ref{low}
excludes $C^1$ patches. The proof of Theorem~\ref{sections}
applies to $\X=N$. Taking the minimum of the five constants
$c_{\X}$, one for each biholomorphism type, gives the uniform
bound in \eqref{absolute}.
\end{proof}

\medskip
\noindent\textbf{Use of artificial intelligence.}
We used OpenAI Codex to help develop and check parts of the
arguments, edit the manuscript and check references. We take full
responsibility for the contents of this paper.

\Needspace*{5\baselineskip}

\par\bigskip
\noindent\begin{minipage}{\linewidth}
\small\raggedright
\textsc{Kefeng Liu}\\
Mathematical Sciences Research Center, Chongqing University of Technology,\\
Chongqing 400054, China\\
\href{mailto:kefengliu@cqut.edu.cn}{\texttt{kefengliu@cqut.edu.cn}}
\par\bigskip
\textsc{Liangdi Zhang}\\
Mathematical Sciences Research Center, Chongqing University of Technology,\\
Chongqing 400054, China\\
\href{mailto:ldzhang91@163.com}{\texttt{ldzhang91@163.com}}
\end{minipage}

\begin{thebibliography}{99}
\addcontentsline{toc}{section}{References}
\normalsize\raggedright
\setlength{\itemsep}{3.2pt plus .6pt minus .25pt}
\setlength{\parsep}{0pt}
\setlength{\parskip}{0pt}
\interlinepenalty=10000

\bibitem{AW}
L. V. Ahlfors and G. Weill, \emph{A uniqueness theorem for
Beltrami equations}, Proc. Amer. Math. Soc. \textbf{13} (1962), 975--978.

\bibitem{Ant}
S. M. Antonakoudis, \emph{Isometric disks are holomorphic},
Invent. Math. \textbf{207} (2017), 1289--1299.

\bibitem{AJ}
P. Apisa and L. Jia, \emph{Contractive orbit closures and the
classification of totally geodesic subvarieties of Teichm\"uller
space}, \arxiv{2612.29359v1} (2026).

\bibitem{ABR}
S. Axler, P. Bourdon and W. Ramey, \emph{Harmonic Function Theory},
2nd ed., Grad. Texts in Math. \textbf{137}, Springer, New York, 2001.

\bibitem{BersEmbed}
L. Bers, \emph{Spaces of Riemann surfaces as bounded domains},
Bull. Amer. Math. Soc. \textbf{66} (1960), 98--103.
\emph{Correction to ``Spaces of Riemann surfaces as bounded
domains''}, ibid. \textbf{67} (1961), 465--467.

\bibitem{Bishop}
E. Bishop, \emph{Differentiable manifolds in complex Euclidean
space}, Duke Math. J. \textbf{32} (1965), 1--21.

\bibitem{CG}
D. Calegari and D. Gabai, \emph{Shrinkwrapping and the taming of
hyperbolic 3-manifolds}, J. Amer. Math. Soc. \textbf{19} (2006), 385--446.

\bibitem{EK}
C. J. Earle and I. Kra, \emph{On isometries between Teichm\"uller spaces},
Duke Math. J. \textbf{41} (1974), 583--591.

\bibitem{Freeman}
M. Freeman, \emph{Local complex foliation of real submanifolds},
Math. Ann. \textbf{209} (1974), 1--30.

\bibitem{Fu}
S. Fu, \emph{Estimates of invariant metrics on pseudoconvex domains
near boundaries with constant Levi ranks}, J. Geom. Anal.
\textbf{24} (2014), 32--46.

\bibitem{Gardiner}
F. P. Gardiner, \emph{Teichm\"uller Theory and Quadratic Differentials},
Pure and Applied Mathematics, John Wiley \& Sons, New York, 1987.

\bibitem{GSurvey}
S. Gupta and H. Seshadri, \emph{Complex geometry of Teichm\"uller
domains}, in \emph{Handbook of Teichm\"uller Theory}, Vol.~VII,
A. Papadopoulos (ed.), EMS Press, 2020, 63--87.

\bibitem{GS}
S. Gupta and H. Seshadri, \emph{On domains biholomorphic to
Teichm\"uller spaces}, Int. Math. Res. Not. IMRN 2020,
no.~8, 2542--2560.

\bibitem{Hubbard}
J. H. Hubbard, \emph{Teichm\"uller Theory and Applications to
Geometry, Topology, and Dynamics}, Vol.~1, Matrix Editions,
Ithaca, NY, 2006.

\bibitem{Jia}
L. Jia, \emph{Totally geodesic submanifolds of Teichm\"uller space in
complex dimension at least three}, \arxiv{2609.15602v1} (2026).

\bibitem{KLPW}
L. Kuai, J. Liu, X. Pu and L. Wang, \emph{Local nonconvexity of
bounded realizations of Teichm\"uller spaces}, \arxiv{2612.20983v1}
(2026).

\bibitem{KLW}
L. Kuai, K. Liu and Y. Wu, \emph{Rigidity of complex bounded domains
with finite-volume quotients}, \arxiv{1801.00459v3} (2026).

\bibitem{LP}
J. Liu and X. Pu, \emph{Bounded realizations and local nonconvexity
of totally geodesic submanifolds in Teichm\"uller spaces},
\arxiv{2612.29151v1} (2026).

\bibitem{LPW}
J. Liu, X. Pu and L. Wang, \emph{Local convexity obstructions for
bounded realizations of Teichm\"uller space}, \arxiv{2611.04653v1} (2026).

\bibitem{LW}
J. Liu and H. Wang, \emph{Localization of the Kobayashi metric
and applications}, Math. Z. \textbf{297} (2021), 867--883.

\bibitem{Miyachi}
H. Miyachi, \emph{A rigidity theorem for holomorphic disks in
Teichm\"uller space}, Proc. Amer. Math. Soc. \textbf{143} (2015),
2949--2957.

\bibitem{Nehari}
Z. Nehari, \emph{The Schwarzian derivative and schlicht functions},
Bull. Amer. Math. Soc. \textbf{55} (1949), 545--551.

\bibitem{Pom}
Ch. Pommerenke, \emph{Boundary Behaviour of Conformal Maps},
Grundlehren Math. Wiss. \textbf{299}, Springer, Berlin, 1992.

\bibitem{PW}
X. Pu and L. Wang, \emph{Geometry of bounded domains with piecewise
smooth boundary}, \arxiv{2604.27337v3} (2026).

\bibitem{Roy}
H. L. Royden, \emph{Automorphisms and isometries of Teichm\"uller
space}, in \emph{Advances in the Theory of Riemann Surfaces},
Ann. of Math. Stud. \textbf{66}, Princeton University Press,
Princeton, NJ, 1971, 369--383.

\bibitem{Shiga}
H. Shiga, \emph{On analytic and geometric properties of Teichm\"uller
spaces}, J. Math. Kyoto Univ. \textbf{24} (1984), 441--452.

\bibitem{Shiga85}
H. Shiga, \emph{Characterization of quasi-disks and Teichm\"uller
spaces}, Tohoku Math. J. (2) \textbf{37} (1985), 541--552.

\bibitem{Tan}
H. Tanigawa, \emph{Holomorphic mappings into Teichm\"uller spaces},
Proc. Amer. Math. Soc. \textbf{117} (1993), 71--78.

\bibitem{Yau}
S.-T. Yau, \emph{A survey of geometric structure in geometric
analysis}, Surv. Differ. Geom. \textbf{16} (2011), 325--347.

\bibitem{Yeung03}
S.-K. Yeung, \emph{Bounded smooth strictly plurisubharmonic
exhaustion functions on Teichm\"uller spaces}, Math. Res. Lett.
\textbf{10} (2003), 391--400.

\bibitem{Yeung}
S.-K. Yeung, \emph{Geometry of domains with the uniform squeezing
property}, Adv. Math. \textbf{221} (2009), 547--569.

\bibitem{Zimmer}
A. Zimmer, \emph{Smoothly bounded domains covering finite volume
manifolds}, J. Differential Geom. \textbf{119} (2021), 161--182.

\end{thebibliography}
\end{document}